\documentclass[11pt,a4paper]{article}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[hmargin=27mm,vmargin=25mm,headheight=15pt,headsep=7mm]{geometry}
\usepackage{microtype,booktabs,xcolor,fancyhdr}
\usepackage{hyperref}
\definecolor{ink}{HTML}{153D47}
\definecolor{link}{HTML}{006660}
\hypersetup{colorlinks=true,urlcolor=link,linkcolor=link,citecolor=link,
 pdftitle={Monotone circuits for clique and approximate matching},pdfauthor={William Bergamo},
 pdfsubject={Astra Papers 020. Research preprint. Lean proofs of the main results. No peer review.}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\allowdisplaybreaks[1]
\fancypagestyle{opening}{\fancyhead{}}
\begin{document}
\thispagestyle{opening}
\begin{center}
  {\small\sffamily\color{link} ASTRA PAPERS \quad / \quad 020 \quad / \quad PREPRINT\par}
  \vspace{4mm}
  {\LARGE\bfseries\color{ink}Monotone circuits for clique\\[1mm] and approximate matching\par}
  \vspace{4mm}
  {\large William Bergamo\par}
  {\small\itshape Independent Researcher\par}
  \vspace{2mm}
  {\small 28 December 2026 \quad / \quad Version 2\par}
\end{center}
\begin{abstract}
We study deterministic circuits with arbitrary coordinatewise
nondecreasing real gates of fan-in two. For $2\le c<k\le N^{1-\delta}$
with $0<\delta<1$ fixed, the minimum size separating graphs containing a
$k$-clique from $c$-colorable graphs has binary logarithm
$\log k+(c+1)\log(N/k)+o((c+1)\log(N/k))$.
For clique itself this gives the leading exponent of enumeration.
On bipartite graphs with $n$ vertices on each side, distinguishing
graphs containing a perfect matching from graphs with matching
number below $\gamma n$, for any
fixed $0<\gamma<1$, requires at least $2^{n^{1-\eta}}$ gates for
every fixed $\eta>0$ and all sufficiently large $n$. We prove an
index lifting theorem for comparison DAGs at every fixed polynomial
width. For matching we use a direct argument in which a random
vertex sample only needs to succeed with constant probability.
Lean 4 proofs cover both circuit bounds and the lifting theorems.
\end{abstract}

\section{What does monotonicity cost?}
\label{sec:liftguide}
Consider a graph with a missing edge. Adding the edge can create
a clique or complete a matching. It cannot destroy either.
Must an efficient test for one of these properties ever need to
decrease an intermediate value when an edge is added?

A monotone real circuit starts with edge bits and real constants.
Each operation is an arbitrary coordinatewise nondecreasing real
function of at most two arguments. Gates may be shared, with
unrestricted precision and depth. Size counts operation gates.
It is enough that a threshold on the output separates positive
and negative inputs. Binary monotone Boolean circuits are a
special case. We study deterministic circuits. All unmarked
logarithms are binary.

\paragraph{Clique.}
A positive graph contains a clique of size $k$. A negative graph
has a proper coloring with $c<k$ colors. No answer is required on
other graphs. For example, take $k=5$ and $c=2$. Split the vertices as evenly as possible
into two parts. Five vertices put at least three in one part.
Testing for a triangle inside either part therefore succeeds on
every positive graph and fails on every bipartite graph. In
general one can use $\lfloor(k-1)/c\rfloor$ parts and enumerate
the $(c+1)$-sets inside each part.

\begin{theorem}\label{th:partition}
Fix $0<\delta<1$. Uniformly for $2\le c<k\le N^{1-\delta}$, the
minimum size $s_{\min}$ for the promise problem on $N$ vertices
satisfies
\[
  \log s_{\min}=\log k+(c+1)\log(N/k)+o((c+1)\log(N/k)).
\]
This holds for both real and Boolean monotone circuits.
For $c=k-1$ the same estimate holds for deciding $k$-clique
on every graph. In this case $\log s_{\min}\sim\log\binom Nk$.
\end{theorem}
The conclusion compares logarithms of sizes. A factor polynomial
in $N$ can affect this comparison when $c$ stays bounded.
Section~\ref{sec:small} handles that regime by a direct argument.
The general lower bound is Theorem~\ref{thm:cliqueleading}.

\paragraph{Matching.}
On a bipartite graph with $n$ vertices on each side, accept every
graph with a perfect matching and reject every graph with matching
number below $\gamma n$, for fixed $0<\gamma<1$.
Corollary~\ref{cor:perfectnear} gives size at least $2^{n^{1-\eta}}$
for every fixed $\eta>0$ and all sufficiently large $n$. This
includes the half-size gap. A linear exponent for this promise
does not follow. Ordinary algorithms for matching can use
nonmonotone operations.

\paragraph{The distinction from earlier bounds.}
The lifting argument of de Rezende and Vinyals~\cite{ColorLift}
relates clique versus coloring to the task of finding two pigeons
in one hole. Their lower bound already uses comparisons.
The issue here is retaining the leading exponent when the number
of pigeons can be much larger than the width of the address table.
The December note of Claude~\cite{Claude} proves
$(N/k)^{\Theta(k)}$ for monotone Boolean clique and
$2^{\Omega(n)}$ for exact Boolean matching. Its negative matching
instances need not have a constant deficit. Rao~\cite{RaoMatch}
proves a Boolean lower bound with exponent of order $\sqrt n$
for the constant gap. Our main comparison for matching is with
that promise.

\paragraph{How a circuit becomes a search problem.}
Run a circuit on a positive graph and a negative one.
At the output the positive value is larger. At least one child
must have the same strict inequality or the operation would
violate monotonicity. Following the comparisons produces an edge
present only in the positive graph. There may be many paths to
a shared gate. Our lower bound counts each gate once by preparing
exceptional sets at the nodes of the directed acyclic graph (DAG),
in reverse order.

For clique, a row selects one vertex in each of $k$ parts and a
column colors all the vertices. A separating edge exhibits equal
colors at two selected vertices. With three parts of two vertices,
for example, the addresses $(1,2,1)$ and selected colors $(1,2,1)$
give a unique such pair, the first and third parts.
A query reveals the color at one address. We show that if many
answers must be remembered at once then even the comparison DAG
needs nearly the full cost of communicating their addresses.

For matching use a row that is a perfect matching and a column
that gives a small vertex cover. The negative graph consists of
all edges meeting the cover. For example, on four vertices per
side take the four diagonal edges and cover vertices $L_1,R_2$.
The two remaining diagonal edges are valid answers. If we have
already learned that $L_3$ lies outside the cover, only $R_3$
needs testing on the third edge. The proof in
Section~\ref{sec:matchingdag} handles both single remaining
endpoints and whole edges.

\paragraph{Roadmap.}
Section~\ref{sec:domination} finds a sparse independent sample
inside a correlated source, with a small probability of failure.
Section~\ref{sec:index} applies this to one rectangle of rows
and columns. Sections~\ref{sec:fullindex} and~\ref{sec:indexdag}
deal with a sequence of rectangles and then with shared nodes.
For circuit applications see Section~\ref{sec:indexapps}. The
matching proof reuses the sampling estimates directly.
\tableofcontents
\section{A direct argument for a fixed number of colors}\label{sec:small}
The lower bound we eventually obtain by lifting has the right leading
exponent as $c$ grows. For bounded $c$ even a factor of $k$ can change
the answer on a logarithmic scale. A direct argument recovers this
factor. We adapt the score compression of Nunley~\cite[p.~8]{Nunley}
and use a vertex deletion to avoid large tests at every gate at once.

\begin{proposition}\label{prop:small}
For $2\le c<k\le N/2$ put $D=\lceil 4(c+1)c^{c+1}\ln N\rceil$ and
$H=(2D)^c$. A binary monotone real circuit separating $k$-cliques
from $c$-colorable graphs on $N$ vertices has size
\[
                 s\ \ge\ \frac{k}{H^2}\left(\frac{N}{2k}\right)^{c+1}.
\]
\end{proposition}
\begin{proof}
Suppose the number of gates is smaller. Each gate will have a family of at most \(H\) vertex sets of size at most \(c\), including the empty set, each with a real score. For a candidate clique \(K\), read the maximum score on a subset of \(K\). For a coloring \(\chi\), read the maximum score on a set where \(\chi\) is injective. For an edge input use the empty set at zero and the edge at one. For a constant use the empty set at that constant.

At an operation apply its function to the scores of every pair of child sets, assigning that value to their union. Record each union larger than \(c\) as a forbidden vertex set and discard it. There are at most \(sH^2\) recorded sets in the entire DAG. Unary gates can ignore a constant second argument.

\paragraph{Compression.} Process the remaining scored unions in decreasing score order. Select copies of a union \(A\) until some \(T\subseteq A\) is saturated, meaning exactly \(D^{c-|T|}\) selected copies contain \(T\). If a subset was already saturated, take no copies. This preserves capacities at all subsets since each step increases the relevant integer counts by one. The empty union occurs, so the empty set ends saturated. There are at most \(D^c\) copies. Keep every saturated \(T\), scored by the minimum score among selected copies above it. At most \(2^cD^c\) sets survive. Every original union contains a retained subset of at least its score, since that subset saturated no later than its processing and cannot gain further copies.

\paragraph{Positive inputs.} Choose vertices independently with probability \(2k/N\). Delete one vertex per fully selected forbidden set, skipping any already broken one. The expected number left is at least \(2k-sH^2(2k/N)^{c+1}>k\). Hence some \(k\)-set \(K\) contains no forbidden set. On the graph with just this clique, the clique reading at each gate is at least its true value by induction. Indeed the two maximizing child sets lie in \(K\), their union could not have been discarded, and compression only raises the available maximum. This uses one global family of obstructions for all gates, counting a shared gate once.

\paragraph{Negative inputs.} Color the vertices independently and uniformly with \(c\) colors. Condition on a retained \(T\) being injectively colored, with the exact colors there fixed. If a selected copy above it is \(T\) itself, it extends immediately. Otherwise the \(D^{c-|T|}\) selected copies above \(T\) have nonempty remainders, each vertex outside \(T\) occurring in at most \(D^{c-|T|-1}\) such copies by capacity. Greedily choose at least \(D/c\) pairwise disjoint remainders, since each choice removes at most \(cD^{c-|T|-1}\) copies. Each has conditional probability at least \(c^{-c}\) to extend the coloring injectively and these events are independent. Failure probability is at most \(\exp(-D/c^{c+1})\le N^{-4(c+1)}\). Thus the probability that any retained injective set at any operation lacks an injectively colored supporting union is at most \(sH N^{-4(c+1)}<N^{-3(c+1)}<c^{-c}\), since \(sH<N^{c+1}\) under the assumed size bound. Outside this bad event the coloring reading at every gate is \emph{at most} the true value on the complete multipartite graph, by monotonicity and the definition of the retained score.

Fix a maximizing output set for the good clique \(K\) above. Its chance of being injectively colored is at least \(c^{-c}\). There is therefore a good coloring hitting that set. The negative output is at least the coloring reading, which is at least the clique reading, which is at least the positive output. This contradicts strict separation.

\end{proof}

\paragraph{Counting by union size.}
For fixed $c$ we can reduce the power of the logarithm in the
denominator from $2c$ to $c+1$. The idea of grouping by size
goes back to Alon and Boppana~\cite[Lemma~3.13]{AlonBoppana},
whose Theorem~3.16 gives $\Omega_k((N/\log N)^k)$ for fixed
exact Boolean clique. With $p=2k/N$ and $pD\le1$ we obtain
\[
                  s\ \ge\ \frac{k}{5^c(pD)^{c+1}} .
\]
Indeed, for each fixed $r$-set $I$, the number of retained $i$-sets
containing $I$ is at most $\binom{c-r}{i-r}D^{i-r}$. Each is
saturated, so counts $D^{c-i}$ selected copies above it, and
each of the at most $D^{c-r}$ copies above $I$ counts at most
$\binom{c-r}{i-r}$ times. The estimate holds directly for the
input families too. For a pair of child sets let the first have
size $i$, let their intersection have size $t$ and let the second
add $h$ new vertices. Choose the first set, the intersection in
it and then a second set containing that intersection. The expected
number of fully selected forbidden unions per gate is at most
\[
 \sum_{i,t,h:\ i+h>c}
  \binom ci\binom it\binom{c-t}h(pD)^{i+h}
 \ \le\ 5^c(pD)^{c+1}.
\]
The sum of the coefficients without the restriction is
$\sum_i\binom ci\sum_t\binom it 2^{c-t}=5^c$.
Below the improved size bound the expected number of deletions
is again less than $k$ and $sH<N^{c+1}$ still holds. The coloring
argument is unchanged. For example, when $c=2$ and $k$ is of
order $\sqrt N$ this gives $\Omega(N^2/(\log N)^3)$ gates.
\section{Sampling from spread distributions}
For $|V|=N$, a subprobability $\pi$ on subsets of $V$ is
$R$-spread if $\sum_{E\supseteq T}\pi(E)\le R^{-|T|}$ for
every $T\subseteq V$. The empty $T$ tests the total mass.
We use the posterior sampling argument of Mossel, Niles-Weed,
Sun and Zadik \cite{MNWSZ}. We give the quantitative form we
need to retain a distribution of small residual sets. Unless
indicated otherwise logarithms are to base two.

\begin{lemma}\label{lem:spread-frag}
Let $\pi$ be an $R$-spread probability distribution on subsets of $V$.
For an integer $1\le L<N$, suppose that $W$ has the product law of density
$s/2$, where $sR\ge C\log_2(2N)$ with a sufficiently large
absolute constant $C$ and $0<s<1$. Except with probability
at most $2^{-L}$, there exists an $R$-spread subprobability
of mass at least $3/4$ on sets $F\subseteq V\setminus W$ of
size at most $L$ for which $F\cup W$ contains some member of
the support of $\pi$.
\end{lemma}

\begin{proof}
Use independent product samples $B$ of density $\lambda=2^{24}/R$
in at most $\lceil\log_2(2N)\rceil$ rounds. Their union can be
coupled as a subset of $W$. Start with $\pi$ and a size bound
$j=N$. At each round with $j>L$, use the current subprobability
$\rho$. For each of its sets $x$ put $U=B\cup x$, and split its
mass among $x'\subseteq U$ proportionally to
$\rho(x')\lambda^{-|x'|}$. Send this part to $x\cap x'$ unless
the intersection has size greater than $j/2$, in which case
discard it. Decrease $j$ to $\lfloor j/2\rfloor$. The sets only
shrink, so spreadness persists. The support invariant holds
with the union of the samples so far, since
$x'\subseteq B\cup(x\cap x')$.

For clarity, let $Z(U)=\sum_{x\subseteq U}\rho(x)\lambda^{-|x|}$.
With $U$ sampled instead from the unmodified product law of $B$,
the weighted law of $B\cup x$ has density $Z$. Thus $Z<2^{-5j}$
costs at most $2^{-5j}$ in expected discarded mass. On the other
outcomes replace $1/Z$ by $2^{5j}$ and integrate the two
containment indicators. This gives at most
\[
   2^{5j}\sum_{x,x':\,|x\cap x'|>j/2}
        \rho(x)\rho(x')\lambda^{-|x\cap x'|}
   \ \le\ 2^{5j} 2^j (R\lambda)^{-j/2}\le 2^{-6j}.
\]
The middle bound groups the possible intersections by subsets
of $x$ and applies spreadness to $x'$. The sum of both estimates
over distinct $j>L$ is at most $2^{-L}/4$. Apply Markov's
inequality to the total loss and finally remove any positions of
$W$ from the surviving sets.
\end{proof}

\section{Sparse random subsets of correlated binary strings}
\label{sec:domination}

For a finite set $V$ of size $N$, identify a binary word with
its set of ones. Write $B_p$ for the product law of subsets with
inclusion probability $p$. All entropies and relative entropies in
this section are in bits. Given a random subset $Y$, define
\[
  h_Y(p)=\min_{J\subseteq Y}D_{\rm KL}(\mathcal L(J)\Vert B_p),
  \qquad e_Y(p)=\min_{Z\sim B_p}\Pr[Z\not\subseteq Y].
\]
Both minima are over joint laws with the prescribed marginal of
$Y$. In the first minimum $J\subseteq Y$ is required almost surely.
In the second $Z$ is exactly a product sample and we allow errors
in the inclusion. We can estimate both quantities in the worst
case from local entropy alone.

\begin{theorem}\label{thm:couple}
Fix $1/2<z<1$. Consider the class of all random subsets $Y$
of $V$ such that
\begin{equation}\label{eq:localcap}
  \Pr[Y|_T=\sigma]\le z^{|T|}
        \qquad(T\subseteq V,\ \sigma\in\{0,1\}^T).
\end{equation}
Let $w$ be the smallest positive integer with
$z+z^2+\cdots+z^w\ge1$. For any fixed $s>0$ and $q=N^{-s}$,
\[
     \sup_Y h_Y(q)=N^{1-sw+o(1)},\qquad
     \sup_Y e_Y(q)=N^{\min(0,1-sw)+o(1)}.
\]
At $sw=1$ the second supremum stays bounded away from zero.
In particular, for each fixed $s,A>0$, taking $z$ sufficiently
close to $1/2$ ensures a coupling with a product $q$-sample
inside $Y$ except with probability at most $N^{-A}$ for all
sufficiently large $N$.
\end{theorem}

For the lower bounds let $z_w$ be the unique root in $(1/2,1)$
of $\sum_{j=1}^w z_w^j=1$. Then $z_w\le z$. On each of
$\lfloor N/w\rfloor$ disjoint blocks of $w$ bits, independently
use product density $z_w$ conditioned on avoiding all ones.
Give leftover bits their fair product law. In one block all-ones
projection probabilities only decrease under conditioning.
For a $k$-bit word with a zero the probability is at most
\[
         z_w^{k-1}(1-z_w)/(1-z_w^w)=z_w^k.
\]
This follows from the root equation, and proves \eqref{eq:localcap}.
Every $J\subseteq Y$ avoids the complete blocks, an event of
probability $(1-q^w)^{\lfloor N/w\rfloor}$ under $B_q$.
Its negative logarithm lower bounds $h_Y(q)$ by data processing,
and its complement's probability lower bounds $e_Y(q)$.

For the upper bounds we need only a consequence of
\eqref{eq:localcap}. Fix $u=w-1$ and
$c=-\log_2\big(\sum_{j=1}^u z^j\big)>0$. For every matching
$\mathcal F$ of disjoint nonempty sets of size at most $u$,
\begin{equation}\label{eq:avoidmatch}
       \Pr[\text{$Y$ contains no member of $\mathcal F$}]
                           \le 2^{-c|\mathcal F|}.
\end{equation}
Indeed, on each set order the positions and specify its first
zero. A first zero at position $j$ costs $j$ prescribed bits.
The joint probability bound factors across these specifications.
Summing gives \eqref{eq:avoidmatch}. Here $c<1$.

The bound \eqref{eq:avoidmatch} applies to fixed matchings.
For matchings selected using information about $Y$, we will
compare several small samples of a common set to independent
samples and pay explicitly for the choice. To justify that
comparison we need to understand how conditioning on a rare event
in one sample changes a larger sample.

\subsection{Conditioning nested random subsets}

In this subsection the ground set $B$ has size at most $N$.
Take $\lambda$ and $\theta$ to be fixed positive multiples of
$N^{-\beta}$ and $\lceil\log_2(2N)\rceil^{-2}$ respectively,
where $\beta>0$ is fixed. Draw a $\theta$-sample
$U$ of $B$ and then form $S$ by keeping each element of $U$
independently with probability $\lambda/\theta$. In particular
$S$ has product density $\lambda$.

\begin{lemma}\label{lem:core-mixture}
For fixed $d>0$ and integer $u>d$, let $\mathcal A$ be any event
determined by $S$ of probability at least $\lambda^d$. The law
of $U$ given $\mathcal A$ has total variation distance $o(1)$
from a mixture of laws of the form
\[
                   U_0\cup T,\qquad
          U_0\sim B_\theta\text{ on }B,\qquad |T|\le u-1,
\]
where $T\subseteq B$ is fixed in each component. The bound is
uniform over $B$ and $\mathcal A$.
\end{lemma}

\begin{proof}
Fix $\delta>0$ and $0<\sigma<1$ with
$(d+\delta)/(1-\sigma)<u$. Begin with the event $\mathcal A$.
While the remaining event has probability at least
$\lambda^{d+\delta}$, take a largest $T$ such that, conditionally
on that event,
\[
                 \Pr[T\subseteq S]\ge\lambda^{\sigma|T|}.
\]
The empty set qualifies. The product upper bound on the
unconditional probability gives $|T|\le(d+\delta)/(1-\sigma)<u$.
Separate out and remove the part of the remaining event with
$T\subseteq S$. This procedure terminates on the finite space.
The unprocessed part has conditional mass at most
$\lambda^\delta$ within $\mathcal A$.

In each separated part the law $\rho$ of $S$ outside $T$
has density at most $\lambda^{-(d+\delta)}$ with respect to the
product $\lambda$-law there. Indeed the piece had probability
at least $\lambda^{d+\delta+\sigma|T|}$ and already paid for
including $T$, which has product probability $\lambda^{|T|}$.
Every singleton outside $T$ has probability at most
$\lambda^\sigma$ under $\rho$ by maximality.
Inside $T$ inclusion in $U$ is forced. Outside $T$ the
conditional channel from $S$ to $U$ is unchanged. We show that
its output is $o(1)$ in total variation from product
$\theta$ on those positions.

Here is an elementary moment bound. For any law $\nu$ of binary
variables $X_i$ on at most $N$ positions put
\[
 W_j(\nu)=\sum_{|A|=j}\left(
             \mathbb E_\nu\prod_{i\in A}(X_i-\lambda)\right)^2 .
\]
For fixed $j,C$ and any $\nu$ of density at most $N^C$
relative to product $\lambda$, we have $W_j(\nu)=
O_{j,C}((1+\log_2 N)^j)$. In fact for $j\ge1$ this bound can
be multiplied by $M_\nu+N^{-1}$, where
$M_\nu=\max_i\Pr_\nu[X_i=1]+\lambda$ (zero maximum on the
empty ground set).

To see this use induction on $j$, with $W_0=1$, proving the
claim for every fixed $C$ at each step. For a fixed ordering put
$a_i=\Pr_\nu[X_i=1\mid X_{<i}]$. The entropy chain rule gives
\[
    \sum_i\mathbb E\,D_{\rm KL}(\mathrm{Ber}(a_i)\Vert
                              \mathrm{Ber}(\lambda))
                \le C\log_2 N.
\]
Write $w_i=\mathbb E|a_i-\lambda|$. Cauchy--Schwarz and
the bound of squared Hellinger distance by relative entropy
give
\[
 \sum_i w_i^2\le 2M_\nu C\log_2 N.
\]
Indeed factor $|a_i-\lambda|$ as
$|\sqrt{a_i}-\sqrt\lambda|(\sqrt{a_i}+\sqrt\lambda)$.
The expected square of the first factor is bounded by the
expected relative entropy, using $-\ln x\ge2(1-\sqrt x)$
on probability ratios.

Group the terms of $W_j$ by the last element $i$ of $A$.
Inside the expectation one may replace $X_i$ by $a_i$. Split the
resulting signed weight $a_i-\lambda$ into positive and negative
parts. Each part of mass $w\ge N^{-j-2}$, normalized on the
preceding positions, has density at most $N^{C+j+2}$ relative
to the product law there. Its squared contribution, before
the two signs are combined, is at most
$w^2 O_{j,C}((1+\log_2 N)^{j-1})$ by induction. A smaller part
contributes at most $N^{j-1}N^{-2j-4}$ by the trivial bound.
Use $(x-y)^2\le2(x^2+y^2)$ and sum over $i$. The estimate for
$\sum_i w_i^2$ proves both bounds.

For the channel calculation expand densities in products of the
centered, variance-one coordinate functions at the two rates.
These products are orthonormal bases by independence and dimension.
Under the reference experiment the correlation per coordinate is
\[
             r=\sqrt{\lambda(1-\theta)/
                                (\theta(1-\lambda))}.
\]
Thus the coefficient on $A$ of the output density equals the
input coefficient times $r^{|A|}$, by taking the conditional
expectation of each output factor. For fixed $j\ge1$ the squared
norm contributed at level $j$ is
\[
 \frac{r^{2j}}{(\lambda(1-\lambda))^j}W_j(\rho)
       \le (4/\theta)^j\,O_{j,\beta,d}\big(
                  (\lambda^\sigma+N^{-1})(1+\log_2 N)^j\big)=o(1).
\]
Above level $u-1$ the total is at most
$r^{2u}\lambda^{-(d+\delta)}=o(1)$ by the density bound and
Parseval. Cauchy--Schwarz now gives the asserted total variation
estimate, also after mixing the components and allocating the
discarded mass arbitrarily.
\end{proof}

\subsection{A variational choice of a sparse subset}

For $0<p\le1/2$ write $h(p)=h_Y(p)$ and $e(p)=e_Y(p)$.
Both minima exist by compactness. For a minimizing pair for $h(p)$ take
$f$ to be the density of $J$ with respect to $B_p$. Whenever
$(x,y)$ has positive joint mass and $z\subseteq y$, we have
$f(z)\ge f(x)$. Otherwise moving a little mass from $(x,y)$ to
$(z,y)$ gives a strict decrease, with directional derivative
$\log_2(f(z)/f(x))$ or $-\infty$ when $f(z)=0$. Taking first
$z\subseteq x$ proves that $f$ is decreasing on the whole cube,
since nonnegativity suffices when $f(x)=0$. Taking $z=y$ gives
$f(Y)=f(J)>0$ almost surely.

For any $F\subseteq V$ define
\[
              R_F=\frac{f(J\cup F)}{f(J)}.
\]
It follows that $\mathbf1_{\{F\subseteq Y\}}\le R_F\le1$. For
$U$ a $\theta$-thinning of $J$, independent of $Y$ given $J$,
write $b(U,F)=\mathbb E[R_F\mid U]$. Under the product reference
on $J$, conditional on $U$, the bits outside $U$ are independent
of rate $p'=p(1-\theta)/(1-p\theta)$. Hence with
$g(U)=\mathbb E_{K\sim B_{p'}} f(U\cup K)$,
\begin{equation}\label{eq:dom-ratio}
 b(U,F)=\frac{g(U\cup F)}{g(U)},\qquad
 b(U,T\cup\{v\})\le b(U\cup T,\{v\})
\end{equation}
whenever the observations on the right are feasible. In fact
tilting by $f(J)$ cancels the denominator in $R_F$. On terms
where $f(J)$ vanishes the numerator vanishes too. The inequality
uses that $g$ decreases under inclusion.

Next take $S$ to be an independent $(\lambda/\theta)$-thinning
of $U$, so $S$ has the conditional law of a $\lambda$-thinning
of $J$. Fix an ordering of $V$ and write $S_{<v}$ for the bits
before $v$. Then
\begin{equation}\label{eq:dom-prefix}
 \Pr[v\in S\mid S_{<v}]
        =\lambda p\,\mathbb E[R_{\{v\}}\mid S_{<v}]
        =\lambda p\,\mathbb E[b(U,\{v\})\mid S_{<v}].
\end{equation}
Indeed, under the product reference the event $v\in S$ is
independent of the prefix and has probability $\lambda p$.
Forcing that event in the conditional expectation of $f(J)$
simply inserts $v$ into $J$. Tilt by $f$ as above. The second
equality follows since $S$ is sampled from $U$ alone.

Fix a small constant $\alpha>0$, set $q=\alpha\lambda p$,
and let $\mathcal A_v$ denote the event that the conditional
probability on the left of \eqref{eq:dom-prefix} is less than
$q$. Then
\begin{equation}\label{eq:cheap-law}
      \max\{h(q),e(q)\}\le 2q\sum_{v\in V}\Pr[\mathcal A_v].
\end{equation}
To see this sample $S$ in order using independent uniform numbers
on $[0,1]$ compared to its successive conditional probabilities.
Outside $\mathcal A_v$ put $v$ into a set $X$ if the same
uniform number is below $q$. On $\mathcal A_v$ leave $v$ out
of $X$. Since $X\subseteq S$, we can couple $X$ inside $Y$ by
resampling $J,Y$ conditionally on $S$. In the entropy chain
rule for $X$ relative to $B_q$, additionally conditioning on
the earlier uniform numbers only increases the upper bound by
convexity. Given these numbers the next cost vanishes unless
$\mathcal A_v$ occurs, when it is $-\log_2(1-q)\le2q$.
Also generate the exact product sample by comparing every
uniform number to $q$. Its chance of differing from $X$ is at
most $q\sum_v\Pr[\mathcal A_v]$ by independence from the
prefix. This proves \eqref{eq:cheap-law}.

\subsection{From low conditional probabilities to small disjoint sets}

Fix $0<d<u$. Choose $0<\zeta\le1/4$ with binary entropy
$H_2(\zeta)\le c/4$ and set $\alpha=\zeta/64$. From now on take
$\theta=\lceil\log_2(2N)\rceil^{-2}$. Generate $K$ by keeping
half the elements of $J$ independently. Generate $U$ by keeping
each element of $K$ with probability $2\theta$, then take $S$
as before. Put $b_K(v)=\mathbb E[R_{\{v\}}\mid K]$. We have
\begin{equation}\label{eq:dom-half}
      \mathbb E|\{v:b_K(v)\le1/8\}|\le C h(p)/p
\end{equation}
for an absolute constant $C$.

To prove this represent $K=J\cap A$ using a fair product mask
$A$ independent of $J$. Let $r_v=\mathbb E[R_{\{v\}}\mid
 A,J|_A]$. Given $K$, if $b_K(v)\le1/8$ then $v\notin K$.
The conditional probability of $v\notin A$ is at least $1/2$,
as seen by further conditioning on $J$. Also $\Pr[r_v>1/2\mid
K]\le1/4$. Thus with conditional probability at least $1/4$
both $v\notin A$ and $r_v\le1/2$. When $v\notin A$, the
conditional inclusion probability of $v$ in $J$ given $A,J|_A$
equals $pr_v$, by the same forcing calculation as
\eqref{eq:dom-prefix}. If $r_v\le1/2$, the relative entropy of
this bit from $\mathrm{Ber}(p)$ is at least
$(1-1/\sqrt2)^2 p$ by the square-root inequality above.
For each fixed $A$, the sum of these conditional marginal
relative entropies outside $A$, averaged over $J|_A$, is at most
$h(p)$ by the chain rule and subadditivity of conditional entropy.
This gives \eqref{eq:dom-half}.

For each possible $K$ select all vertices $v$ for which
\[
 b_K(v)\le1/8,\qquad
 \Pr[\mathcal A_v\mid K]\ge(2\lambda)^d,\qquad
 \mathbb E[b(U,\{v\})\mid\mathcal A_v,K]\le\zeta/16.
\]
Let $m$ be their number. Then
\begin{equation}\label{eq:dom-match-step}
       \sum_v\Pr[\mathcal A_v]\le 2\mathbb E m+
                   2C(2\lambda)^d h(p)/p.
\end{equation}
Indeed, by \eqref{eq:dom-prefix} both
$\mathbb E[\mathbf1_{\mathcal A_v} b_K(v)]$ and
$\mathbb E[\mathbf1_{\mathcal A_v} b(U,\{v\})]$ are at most
$\alpha\Pr[\mathcal A_v]$ since each observation precedes $S$
in the sampling chain. Thus the first and third failures
together cost at most a fraction $8\alpha+16\alpha/\zeta\le1/2$
of the sum. Among vertices passing the first test, the contribution
from failure of the second is at most
$C(2\lambda)^d h(p)/p$ by \eqref{eq:dom-half}.

For each selected $v$, apply Lemma~\ref{lem:core-mixture} on
the fixed ground set $K$ to $\mathcal A_v$ at rates $2\theta$
and $2\lambda$. This gives a $T_v\subseteq K$ with $|T_v|\le
u-1$ such that
\begin{equation}\label{eq:dom-tv}
            \mathbb E[b(U\cup T_v,\{v\})\mid K]\le\zeta/8.
\end{equation}
Here $U$ is a fresh ordinary $2\theta$-thinning of this fixed
$K$, and $b$ is still the function computed from the global
law. Every subset of this $K$ is feasible as an observation.
Indeed the conditional mean before using the mixture is at
most $\zeta/16$, and the function is bounded by one. Use a
component with mean no greater than the mixture mean.

Put $l=\lceil\log_2(2N)\rceil$ and $Q=l^{2u+2}$. The sets
$E_v=T_v\cup\{v\}$ may have high degrees. Among the $u+1$
intervals $[Q^j,Q^{j+1})$, $0\le j\le u$, some interval
$[B,BQ)$ contains no degree of any vertex in at least
$m/(u+1)$ of these sets. This follows by counting missed
intervals, since each set has at most $u$ vertices. Let $T$
consist of all vertices of degree at least $BQ$. Then
$T\subseteq K$ since vertices outside $K$ occur at most once.
Also $|T|\le um/(BQ)$. From the sets missing the chosen
interval delete $T$. The residual sets $F_v=E_v\setminus T$
contain $v$ and have maximum vertex degree less than $B$.
Greedy selection yields a matching of size $b_*$ with
\begin{equation}\label{eq:gapmatch}
   b_*\ge\frac{m}{u(u+1)B},\qquad
   |T|\le\frac{u^2(u+1)b_*}{Q},\qquad
   m\le u(u+1)Q^u b_* .
\end{equation}
For $m=0$ take $T=\varnothing$ and $b_*=0$. Make all choices
deterministically from $K$.

\subsection{Comparing repeated observations to independent samples}

Fix $D>1$ and let $r=\lceil 16(u+D+2)l/c\rceil$. For large $N$,
$r\theta\le1/2$. We first produce $r$ observations $U_i$ of
$K$ so each has the required conditional law given $K$. In the
reference experiment draw $r$ independent samples of density
$p\theta$ together with one further independent product sample
whose density makes their union have density $p/2$. This is
possible since $1-(1-p\theta)^r\le rp\theta\le p/2$.
Use the conditional distribution of the first $r$ samples given
that this union equals the actual $K$. Each observation separately
is a $2\theta$-thinning given $K$, by the coordinatewise
construction. By data processing the relative entropy of the joint
law from the reference product of observations is bounded by the
relative entropy of $K$ from $B_{p/2}$, in turn at most $h(p)$
by thinning $J$. Therefore
\[
             \sum_i H(U_i)-H(U_1,\ldots,U_r)\le h(p),
\]
since the product of the actual marginals minimizes relative
entropy over product references.

Given $K$, draw one fresh $2\theta$-sample on the common set
$T$ of \eqref{eq:gapmatch}. Replace the restrictions of all
$U_i$ to $T$ by this same sample, obtaining $V_i$. Each
conditional marginal given $K$ is unchanged. The old observations
can be recovered from the new ones, $T$ and the $r|T|$ old bits
there. Write $P$ for the joint law of the $V_i$ and $P_0$ for
the product of their individual marginals. Thus
\begin{equation}\label{eq:shared-entropy}
 D_{\rm KL}(P\Vert P_0)
       \le h(p)+H(T)+r\,\mathbb E|T|.
\end{equation}

Given observations $V_1,\ldots,V_r$, let $L$ be the largest size
of a matching of nonempty sets $F$ of size at most $u$ for which
each member satisfies
\[
               \frac1r\sum_{i=1}^r b(V_i,F)\le\zeta/2.
\]
Use zero if there is none. For the actual law,
\begin{equation}\label{eq:shared-mass}
                  \mathbb E_P L\ge \theta^u\mathbb E b_*/2.
\end{equation}
Indeed, fix $K$ and one of the selected $F_v$ in
\eqref{eq:gapmatch}. With probability
$(2\theta)^{|T_v\cap T|}\ge\theta^u$ the common sample includes
$T_v\cap T$. Conditional on this event, each $V_i\cup T_v$ has
the same law given $K$ as $U\cup T_v$ in \eqref{eq:dom-tv},
because the forced positions are already in the union.
By \eqref{eq:dom-ratio},
\[
 b(V_i,F_v)=b(V_i,T_v\cup\{v\})\le b(V_i\cup T_v,\{v\}).
\]
The mean of the average in the test is therefore at most
$\zeta/8$. Markov's inequality gives acceptance with probability
at least $1/2$ under this conditioning. The accepted sets still
form a matching, proving \eqref{eq:shared-mass} by summation.

Under $P_0$ consider any fixed matching of size $j\ge1$.
Couple the observations independently to copies $Y_i$ using the
original joint law of $U,Y$. If that matching passes the test,
then given the observations the expected number of pairs $(i,F)$
with $F\subseteq Y_i$ is at most $\zeta rj/2$ by the indicator
bound on $R_F$. Thus with conditional probability at least $1/2$
there are at most $\zeta rj$ such pairs. Under the original
independent copies this last event has probability at most
\[
        2^{H_2(\zeta)rj} 2^{-c(1-\zeta)rj}\le 2^{-crj/2}
\]
by choosing the exceptional pairs and using \eqref{eq:avoidmatch}
in each copy. There are at most $(2N)^{uj}$ ordered matchings.
Any submatching of a matching passing the test passes too.
Consequently
\[
  P_0[L\ge j]\le 2(2N)^{uj}2^{-crj/2}\le 2^{-crj/4},
 \qquad
  \log_2\mathbb E_{P_0}2^{crL/8}=O(N^{-D}).
\]
Comparing $P$ with $P_0$ tilted by $2^{crL/8}$ and using
nonnegativity of relative entropy gives
\[
   \frac{cr}{8}\mathbb E_P L
          \le h(p)+H(T)+r\mathbb E|T|+O(N^{-D})
\]
by \eqref{eq:shared-entropy}. Bound $H(T)$ by cross entropy
with the product law of density $N^{-D-2}$ to obtain
\[
         H(T)\le (D+2)l\,\mathbb E|T|+O(N^{-D}).
\]
Use \eqref{eq:gapmatch} and \eqref{eq:shared-mass}. The cost
proportional to $\mathbb E b_*$ on the right is
$O_{u,c,D}(r/Q)$ times $\mathbb E b_*$, whereas its coefficient
on the left is at least $cr\theta^u/16$. Since
$Q\theta^u=l^2$, the former is absorbed for large $N$. It follows
that for constants $C_1,C_2$ independent of $N,p$,
\begin{equation}\label{eq:dom-n-good}
           \mathbb E m\le C_1 l^{C_2}(h(p)+N^{-D}).
\end{equation}

\subsection{Iteration and the sharp exponent}

Combine \eqref{eq:cheap-law}, \eqref{eq:dom-match-step} and
\eqref{eq:dom-n-good}. With $q'=\alpha\lambda p$, for every
fixed $0<d<u$ and $\lambda$ any fixed positive multiple of
$N^{-\beta}$, $\beta>0$ fixed, we have
\begin{equation}\label{eq:dom-iteration}
  \frac{\max\{h(q'),e(q')\}}{q'}
        \le C_3 l^{C_4}
             \left((p+\lambda^d)\frac{h(p)}p+N^{-D}\right).
\end{equation}
The constants may depend on the fixed parameters. They apply
uniformly for $0<p\le1/2$.

Take a large fixed integer $k>d+1$, $p_0=1/2$ and
$p_i=N^{-si/k}$ for $1\le i\le k$. Use
$\lambda=p_i/(\alpha p_{i-1})$ in step $i$ and $D>sw+2$.
Since $h(p_0)\le N$ by the empty set, iteration gives
\[
 \frac{\max\{h(q),e(q)\}}{q}
  \le N^{o(1)}
       \left(N^{1-(s/k)\sum_{i=1}^k\min(i-1,d)}+N^{-D}\right).
\]
Only a fixed number of powers of $\log N$ arise here. For any
desired positive slack in the exponent, first take $d$ sufficiently
close to $u=w-1$ from below, then $k$ sufficiently large. The
average in the exponent tends to $d$. Multiplication by
$q=N^{-s}$ proves both upper bounds of Theorem~\ref{thm:couple},
using $e(q)\le1$ as well. This completes the proof.

\paragraph{Finite alphabets.}
Suppose every cylinder on $t$ coordinates has probability at most
$z^t$ on a $b$-letter alphabet, where $1/b<z<1/(b-1)$,
$b\ge2$ fixed. For one prescribed symbol at each coordinate,
let $Y$ be the set of agreements. The conclusions hold for these
agreement sets with $w$ the least integer for which
$(b-1)\sum_{j=1}^w z^j\ge1$. Indeed first disagreement at
position $j$ now has $b-1$ possibilities in the matching bound.
For the lower example take $z_w$ to solve the corresponding
equality, choose the designated symbol with probability $z_w$,
and distribute the rest uniformly before conditioning a block
to avoid total agreement. The other symbols each have probability
$(1-z_w)/(b-1)=z_w(1-z_w^w)$ before conditioning. This gives
the same estimate on every projected word. If $z\ge1/(b-1)$,
even avoiding the prescribed symbol everywhere is possible.

\section{Shattered sets and rectangles for the index gadget}
\label{sec:index}

An $R$-spread probability distribution $\pi$ on subsets of an
$N$-set $V$ assigns mass at most $R^{-|T|}$ to sets containing
$T$, for every $T\subseteq V$. A binary source $Y$ shatters $E$
if the support of $Y|_E$ is the whole cube on $E$.

\begin{theorem}\label{thm:shatterpower}
Fix $1/2<z<1$, $0<a\le1$ and $R=N^a$. Over all $Y$
satisfying \eqref{eq:localcap} and all $R$-spread laws $\pi$,
\[
   \sup_{Y,\pi}\Pr_{E\sim\pi}[\text{$Y$ fails to shatter $E$}]
              = N^{\min(0,1-aw)+o(1)},
\]
where $w$ is as in Theorem~\ref{thm:couple}. The same formula
holds for the probability of some $T\subseteq E$ and
$\sigma\in\{0,1\}^T$ with $\Pr[Y|_T=\sigma]<N^{-4|T|}$.
In particular, for any fixed $a,A>0$, whenever $R\ge N^a$,
some fixed $z>1/2$ suffices for the bad mass to be at most
$N^{-A}$ for all sufficiently large $N$.
\end{theorem}

\begin{proof}
For the lower bound use the disjoint $w$-blocks and the source
from Theorem~\ref{thm:couple}. Give each block mass
$\min(R^{-w},1/\lfloor N/w\rfloor)$ under $\pi$ and put any
remaining mass on the empty set. This is $R$-spread and gives
the stated lower bound. If desired, in the nontrivial range
$aw>1$, take the empty-set mass instead on singletons with
enough residual capacity when $a<1$.

For the upper bound we use two elementary facts. First, the
posterior splitting proof of Lemma~\ref{lem:spread-frag} down to
size zero gives the following statement. If the set sizes are
bounded by $N$ and the law is $R$-spread, a product sample of
density $C\log_2(2N)/R$ contains a member of its support with
probability at least $1/2$, for large enough absolute $C$ and
$R\ge N^a$. Indeed start the splitting at $j=N$ and iterate
until zero. The sum of expected losses is at most
$1/31+1/63$. Only the initial size bound matters here. The ground
set may be much larger than $N$.

In particular, for an $R$-spread subprobability of mass
$t\in(0,1]$ this success probability is at least $t/4$. To see
it take $\lceil1/t\rceil$ disjoint copies of the ground set,
choose a copy uniformly and use the normalized law in that
copy. The resulting probability is $R$-spread. Apply the
preceding fact and a union bound over the copies.

Second, prescribe any word $\sigma_E$ on each set in a fixed
family. Color the vertices independently with fair bits. Also
retain vertices independently at rate $p$, independently of
the colors. Then the probability that some fully retained set
agrees with its prescribed word is minimized when all
prescriptions are one. This is the sign alignment argument
of \cite[Claim 2.5]{ColorLift}. Indeed fix the retention mask
and all but one color. Either some set avoiding this vertex
already succeeds, or the successful choices are the union of
the demands of the remaining viable sets. Aligning the demands
can only decrease the number of choices. Apply this one vertex
at a time.

Take the restriction of $\pi$ to the bad sets, with mass $t$.
For the shattering claim choose a missing word on each such
set. With $p=2C\log_2(2N)/R$, a fully retained set agreeing
with its word exists with probability at least $t/4$ by
alignment and the first fact at density $p/2$. For any fixed
coloring the agreement set of $Y$ with that coloring has the
same projection bound, and can never contain any set agreeing
with its missing word. A product sample contained in the
agreement set cannot witness success. Therefore the success
probability, conditionally on any coloring, is at most
$\sup_Y e_Y(p)$. For every fixed $0<s<a$ we have $p\le N^{-s}$
eventually and $e_Y(p)\le e_Y(N^{-s})$ by thinning. Apply
Theorem~\ref{thm:couple} and let $s$ approach $a$ from below.

Finally delete from the law of $Y$ every outcome realizing a
nonempty pattern of probability less than $N^{-4|T|}$.
The lost mass is at most
$\sum_{j\ge1}\binom Nj 2^jN^{-4j}=O(N^{-3})$. After
renormalizing, the projection bound holds with any fixed
$z'>z$ for all large $N$. Choose $z'$ so close that
$\sum_{j=1}^{w-1}(z')^j<1$, keeping the same $w$. Now each
bad set in the stronger sense misses some word, so the first
upper bound applies.
\end{proof}

\subsection{Polynomial widths for the index gadget}

Alice has $x\in[m]^n$ and Bob has $y\in\{0,1\}^{n\times m}$.
The index output is the word $(y_{i,x_i})_{i=1}^n$. Lovett,
Meka, Mertz, Pitassi and Zhang \cite[Section 4]{LMMPZ} asked
whether low entropy deficiency on the two sides guarantees a
large subcube in the output. Beame and Koroth
\cite[Conjecture 1.1 and Theorem 1.2]{BeameKoroth} gave
counterexamples for small logarithmic widths. Here is a result
for every fixed polynomial width. It also gives different costs
to the entropy deficiencies on the two sides.

\begin{theorem}\label{thm:index-large}
Fix $\epsilon,b>0$ with $b<1$. There is an $\eta>0$ such that
for all sufficiently large $n$, all $m\ge n^\epsilon$ and
$m^b\le R<m$ the following holds. For nonempty sets
$X\subseteq[m]^n$ and $Y\subseteq\{0,1\}^{n\times m}$ put
\[
       D_X=n\log_2 m-\log_2 |X|,\qquad
       D_Y=nm-\log_2 |Y|.
\]
There are a row $x\in X$, a nonempty $Y'\subseteq Y$ and
$I\subseteq[n]$ with
\begin{equation}\label{eq:index-cost}
      |I|\log_2(m/R)\le D_X+\frac{\log_2(1+1/R)}{\eta}D_Y
\end{equation}
such that the index outputs on $\{x\}\times Y'$ are a full
subcube, fixed on $I$ and free on its complement.
\end{theorem}

\begin{proof}
Put $N=nm$, so $R\ge N^{b\epsilon/(1+\epsilon)}$. Take
$z=2^{-1+\eta}$ sufficiently close to $1/2$ for
Theorem~\ref{thm:shatterpower} at that exponent, with
bad mass less than one. Throughout use uniform laws on the
current nonempty subsets of $X$ and $Y$.

Maintain a set $I$ of fixed output coordinates with fixed
Alice pointers there. Also maintain a set of fixed Bob cells.
Each pointer on $I$ points to a fixed cell, and every remaining
pointer avoids all fixed cells. Maintain the two deficiencies
on the remaining Alice coordinates and remaining Bob cells
respectively. Initially all coordinates and cells are free.

If some $t$ remaining Alice coordinates have a word of probability
greater than $R^{-t}$, fix those coordinates to that word and
add them to $I$. Fix the $t$ selected Bob cells to their most
frequent joint word. Alice's deficiency decreases by at least
$t\log_2(m/R)$ and Bob's does not increase.

If some set $T$ of $t$ unfixed Bob cells has a word of probability
greater than $2^{-(1-\eta)t}$, fix that word. This decreases
Bob's deficiency by at least $\eta t$. To restore the pointer
condition let $F$ be the intersection of $T$ with the remaining
Alice pointers. Some value $F_0$ has probability at least
\[
                R^{-|F_0|}(1+1/R)^{-t},
\]
since the displayed weights sum to one over all subsets of $T$.
Condition Alice on this value, and add the $|F_0|$ corresponding
coordinates to $I$. Their pointer values and pointed bits are
now fixed. Alice's deficiency changes by at most
\[
           -|F_0|\log_2(m/R)+t\log_2(1+1/R).
\]
These steps preserve nonemptiness and the pointer condition.
They show that the sum of the remaining Alice deficiency,
$|I|\log_2(m/R)$ and the remaining Bob deficiency times
$\log_2(1+1/R)/\eta$ never increases. Every step fixes a new
cell, so termination and \eqref{eq:index-cost} follow.

On termination the law of the remaining pointer sets on the
original ground set is $R$-spread. A pattern containing two
pointers in the same row has zero probability. For the other
patterns this is precisely the stopping condition on Alice.
Fill the fixed Bob cells with fresh independent fair bits for
the application of Theorem~\ref{thm:shatterpower}. This law
has the required projection bound on the original ground set.
No remaining pointer uses a replaced bit. The theorem supplies
a single row on which every word on the free outputs occurs.
Use the retained Bob subset for $Y'$, with the actual fixed
bits. This proves the claim, including the case $I=[n]$.
\end{proof}

For instance $R=\sqrt m$ gives
\[
     |I|=O_\epsilon\left(\frac{D_X}{\log m}+
                            \frac{D_Y}{\sqrt m\log m}\right).
\]
This proves the stated polynomial range of the subcube
conjecture for distributions as well, taking the Cartesian product
of their supports. This does not apply to a restricted joint support.
For example, with even $m$ one can draw a uniform pointer and
then a uniform balanced string with zero at the pointer, independently
per table. The marginal deficiencies are zero and $O(n\log m)$,
yet the joint output is identically zero. The logarithm of the
support size bounds Shannon, collision and min-entropy from
above, by concavity, Cauchy--Schwarz and averaging respectively.
For fixed $0<b<1$ and $R=m^b$ the coefficient of $D_X$ in
\eqref{eq:index-cost} is asymptotically attained with negligible
Bob contribution relative to $D_X$. Indeed, on $j$ coordinates
restrict Alice to $\lfloor R\rfloor$ pointer values and fix all
the corresponding Bob cells to zero. Then $|I|\ge j$,
$D_X=j\log_2(m/\lfloor R\rfloor)$ and $D_Y=j\lfloor R\rfloor$.
Another choice, $R=m/2$, gives $|I|=O_\epsilon(D_X+D_Y/m)$.

\paragraph{Scope.}
The output values on $I$ are chosen in the argument. A
simulation of a communication protocol may require adversarially
specified values on precisely these positions. The subcube
statement alone does not provide such a simulation.

\section{Deterministic lifting at every fixed polynomial width}
\label{sec:fullindex}

For a relation $\mathcal R\subseteq\{0,1\}^n\times\mathcal O$
assume every word $z$ has at least one correct answer $o$,
meaning $(z,o)\in\mathcal R$. Write $D_q$ for the least
worst-case number of bit queries in a deterministic decision
tree for $\mathcal R$. Write $D_c$ for the deterministic
communication cost in bits when the two players have respectively
$x\in[m]^n$ and $y\in\{0,1\}^{n\times m}$, with desired answer
for $z_i=y_{i,x_i}$. Both players reach a common labeled leaf.

\begin{theorem}\label{thm:fullindex}
For every fixed $d\ge 1$ and $\varepsilon>0$, whenever $m$ is
sufficiently large and $n\le m^d$,
\[
 (1-\varepsilon)D_q\log_2 m\ \le\ D_c\
                      \le (\lceil\log_2 m\rceil+1)D_q .
\]
\end{theorem}

The upper bound follows by transmitting the pointer and the
selected bit for each query. For the lower bound we construct a
decision tree by following the communication protocol. The
density restoration argument in \cite{LMMPZ} supplies the
starting point. Two difficulties arise for small $m$. Answering
a long list of queries can exhaust the local entropy of Bob's
remaining bits. Conversely, fixing cells to restore that entropy
can force a query answer. We handle the first issue by retaining
a law that can realize a randomly labeled subset of the remaining
cells. To handle the second, we use several nested random
subsets and ask the resulting lists of queries in reverse order.
Each list is much shorter than the previous one in the
construction. The number of levels depends only on the fixed
parameters.

All logarithms in this section are to base two. The notation
$f\gg g$ in sampling hypotheses means that $f/g$ tends to
infinity. Take
$N=m^{d+1}$ as an upper bound on the number of cells, rounding
up if necessary, and put $l=\lceil\log_2(2N)\rceil$.
The estimates apply to arbitrary subsets of this universe.
A product mask is a set of positions selected independently
at a specified rate. A randomly labeled mask also assigns
independent fair bits on these positions. A word matches it
if it has the given labels there.

\subsection{Sparse masks for sources with weaker matching bounds}
\label{subsec:weakmatches}

We use the following perturbation of Theorem~\ref{thm:couple}.
Here a matching is a list of disjoint nonempty sets and a
prescribed word on each set. Avoiding it means matching none
of the prescribed words.

\begin{lemma}\label{lem:weakmatch}
For fixed $d,\omega>0$ there is an integer $u$ such that
for every sufficiently small fixed $\delta>0$ the following
holds. Suppose a law on binary strings on at most $N$ cells
satisfies
\begin{equation}\label{eq:weakmatching}
 \Pr[\text{avoid the matching}]\le 2^{-m^{-\delta}j}
\end{equation}
for every matching of $j\ge m^\delta$ sets of size at most $u$.
A product mask of rate at most $m^{-\omega}$ is shattered by
the law with probability $1-o(1)$, uniformly over these laws.
\end{lemma}

\begin{proof}
We detail how the parameters in the proof of
Theorem~\ref{thm:couple} change. For each fixed coloring flip
bits to make agreements into ones, so it suffices first to
couple a product sample into these ones. Choose
\[
 u>16(d+2)/\omega+2,\qquad k>2u,\quad
 d'=u-\tfrac12,\qquad
 p_0=1/2,\quad p_i=m^{-\omega i/(2k)}\quad (1\le i\le k).
\]
Here $d'$ replaces the parameter called $d$ in
\eqref{eq:dom-iteration}. In that proof now use
\[
 c=m^{-\delta},\quad \zeta=c^2,\quad
 \alpha=\zeta/64,\quad \theta=m^{-2\delta},\quad
 Q=\lceil m^{4\delta}\theta^{-u}\rceil,\quad
 \lambda=p_i/(\alpha p_{i-1})
\]
in step $i$. Use $r=\lceil 16(u+4)l/c\rceil$ observations.
For large $m$ we have $H_2(\zeta)\le c/4$ and $r\theta<1/2$.
All the exponents hidden in $O(\delta)$ below have constants
depending only on $u,k,d,\omega$.

The proof of Lemma~\ref{lem:core-mixture} at rates
$2\lambda,2\theta$ still applies, with error $o(\zeta)$.
For detail, fix $\kappa,\sigma>0$ so that
$(d'+\kappa)/(1-\sigma)<u$. The discarded fraction is
$O(\lambda^\kappa)$, the low-level squared norm at
$j<u$, $j\ge1$, is
$O(\theta^{-j}(\lambda^\sigma+N^{-1})l^j)$, and the remaining
squared norm is $O(\theta^{-u}\lambda^{u-d'-\kappa})$.
When the exponents are evaluated at $\delta=0$, all three
powers of $m$ are strictly negative since
$\lambda=\Theta(m^{-\omega/(2k)+2\delta})$.
Thus for small enough $\delta$ even the square roots are
$o(m^{-2\delta})$. The variance calculation uses only that
$2\theta<1$ and $2\lambda<2\theta$, valid for positive
$\delta$ small and $m$ large. This verifies the error needed
for \eqref{eq:dom-tv}. The prefix and half-mask bounds do
not lose any factors from the matching hypothesis.

For the comparison with independent observations use the tail
bound only for $j\ge4m^\delta$. When at most $\zeta rj$
pairs are exceptions, ignore every observation for which fewer
than $m^\delta$ sets remain. This ignores at most $rj/4$ pairs,
so at least $(3/4-\zeta)rj$ avoidances are still charged.
By \eqref{eq:weakmatching} and the binary entropy bound the
probability of this event on the independent words is at most
$2^{-crj/2}$ for large $m$, since $H_2(\zeta)=o(c)$.
Thus the same upper tail $2^{-crj/4}$ for $L$ holds from
$4m^\delta$ onward. This contributes at most
$O(cr(m^\delta+1)+1)$ to the logarithm of the exponential
moment. The entropy comparison and the matching lower bound
are unchanged. The coefficient from encoding the shared set is
absorbed because $c Q\theta^u\to\infty$. The bounds
\eqref{eq:gapmatch}, \eqref{eq:shared-entropy} and
\eqref{eq:shared-mass} therefore bound the expected number of
selected vertices by $m^{O(\delta)}(1+h(p))$.
Indeed all remaining factors are fixed powers of
$Q,l,r,c^{-1},\theta^{-1}$.

Consequently, writing $H_i=h(p_i)/p_i$, the recurrence is
\[
    H_i\le m^{O(\delta)}
         \left(m^{-(\omega/(2k))\min(i-1,d')}H_{i-1}+1\right).
\]
Here the extra $m^{2\delta d'}$ from $\lambda^{d'}$ was
absorbed into $m^{O(\delta)}$. Since $H_0\le 2N$ and the
average of $\min(i-1,d')$ is at least $d'/2$, the contribution
from $H_0$ is $o(1)$ for small enough $\delta$. Hence
$h(p_k)\le m^{-\omega/2+O(\delta)}=o(1)$. The same last-step
bound holds for the coupling error by \eqref{eq:cheap-law}.
If a set is not shattered choose a missing word. Sign
alignment applied to all these words as in
Theorem~\ref{thm:shatterpower} bounds the chance of containing
any bad set at rate $m^{-\omega}$ by the coupling error at
$2m^{-\omega}\le p_k$, by thinning. This proves the lemma.
\end{proof}

\subsection{Answering a query and retaining a law on the other cells}

Write $(\eta,b)$ for the projection bound
\begin{equation}\label{eq:full-local}
               \Pr[Y|_E=\sigma]\le 2^{b-(1-\eta)|E|}
                       \quad\text{for all }E,\sigma.
\end{equation}
For $0<r<1$, consider also the following property of a law on
words. There is a joint law with a labeled mask matched by
the word almost surely, whose mask marginal is pointwise at
most twice the randomly labeled product mask law at rate $r$.
The bound concerns the locations and the labels jointly.
We refer to this as the mask condition at rate $r$.

\begin{lemma}\label{lem:maskpost}
Fix $\xi>0$, set $r=m^{-\xi}$, and choose $\eta_*>0$
sufficiently small in terms of $d,\xi$. Suppose a law $\mu$
has parameters $(\eta_*,b)$ with $0\le b\le1$.
With probability $1-o(1)$ a product mask $U$ of rate at most
$r$ has the following property, simultaneously for every
$E\subseteq U$ and every word $\sigma$ on $E$.
There exists a law on words of the original support realizing
$\sigma$, dominated pointwise by $N^{6(|E|+1)}\mu$, whose
projection outside $E$ satisfies the mask condition at rate $r$.
The empty set $E$ is allowed.
\end{lemma}

\begin{proof}
Fix $E,\sigma$. Make a finite flow network with left vertices
the labeled masks on the complement of $E$, and right vertices
the words of the support realizing $\sigma$. A left vertex is
connected to every word matching it by an edge of capacity two.
The source capacities on the left are twice the probabilities
of the randomly labeled product law. The sink capacities on the
right are $N^{6(|E|+1)}$ times the original word probabilities.
A flow of value one gives the desired joint law. By the
max-flow min-cut theorem, if no such flow exists there is a
family of masks of reference probability greater than $1/2$
whose entire neighborhood has $\mu$-mass below
$N^{-6(|E|+1)}$. Indeed a cut of value less than one cannot
cut any edge between the two sides. Take the masks left on
the source side of this cut.

For each failure delete that entire neighborhood from the
original word set. This loses mass at most
\[
        \sum_{j\ge0}\binom Nj 2^j N^{-6(j+1)}=O(N^{-6}).
\]
The remaining normalized law satisfies $(\eta_*,2)$.
A product mask of rate at most $2r$ is shattered by this
law with probability $1-o(1)$. To see this one may use
Lemma~\ref{lem:weakmatch} at $\omega=\xi/2$. Use fresh parameters
$\widehat u,\widehat\delta$ from that lemma. Any prescribed
matching of $j$ sets of size at most $\widehat u$ is avoided
with probability at most
$4\cdot 2^{\eta_*\widehat u j}(1-2^{-\widehat u})^j$
by counting. For $\eta_*$ small enough this satisfies
\eqref{eq:weakmatching} with $\widehat\delta$ for
$j\ge m^{\widehat\delta}$.

Draw an additional independent product mask $C$ of rate $r$
on all cells. For all but $o(1)$ of the choices of $U$, the
union $U\cup C$ is shattered after deletion with conditional
probability greater than $1/2$. On each such $U$ there cannot
be a failure at any $E\subseteq U$ and word $\sigma$.
Indeed, after adding independent labels, $C$ outside $E$ would
belong to the failing family with probability greater than
$1/2$. This would intersect the event of shattering, which
would require a word in the deleted neighborhood.
\end{proof}

We give two consequences useful after further conditioning.
If $\mu$ satisfies the mask condition at rate $r$ and $\nu$
has pointwise density at most $2^h$ relative to $\mu$, sample
the same conditional mask given the word now drawn from $\nu$.
The resulting mask has density at most $2^{h+1}$ from the
reference law. First, for any matching of $j$ sets of size
at most $u$, the probability of avoiding its words under
$\nu$ is at most
\begin{equation}\label{eq:mask-matching}
                     2^{h+1}\big(1-(r/2)^u\big)^j.
\end{equation}
Indeed a fully selected set with the required labels forces a
match, and these events are independent under the reference.
Second, for each fixed coloring the locations selected with
matching labels have relative entropy at most $h+1$ from
product density $r/2$ by data processing. Thin independently
to rate $q\le r/2$, using retention $2q/r$. The new relative
entropy from $B_q$ is at most
\begin{equation}\label{eq:mask-shrink}
                            (2q/r)(h+1).
\end{equation}
For this contraction reveal the retention mask along with the
input bits on it. Relative to the product reference, the
expected cross entropy of these bits is exactly the retention
rate times the original cross entropy. Their expected entropy
is at least that rate times the original entropy, by the
chain rule. Forgetting the retention mask only decreases the
divergence. In particular when \eqref{eq:mask-shrink} is $o(1)$,
a genuine product sample of density $q$ can be coupled inside
the agreement set except with probability $o(1)$. This follows
by the relative entropy bound on total variation and maximal
coupling.

\subsection{Two facts about spread families}

Use a law $\pi$ on rows, identified with subsets of the ground
set of cells. Suppose it is $R$-spread. The statements below
are uniform in this law. The first is a strengthening of
Lemma~\ref{lem:spread-frag} keeping track of two rows in
each sampling history.

\begin{lemma}\label{lem:two-tags}
Let $W$ be a product mask of rate $p$ with $pR\gg l$.
Fix an integer $L\ge1$. There is a subprobability $\rho_W$
on triples $(x_0,F,x_1)$, a function of $W$, such that
\begin{enumerate}
\item $x_0,x_1$ belong to the support of $\pi$,
$F=x_1\setminus W\subseteq x_0$ and $|F|\le L$.
\item The $x_0$ marginal is dominated by $\pi$ for every $W$.
The $x_1$ marginal averaged over $W$ is dominated by $\pi$.
\item $\mathbb E_W(1-\|\rho_W\|)\le 2^{-L}$.
\end{enumerate}
Retain those $F$ with marginal weight at least $N^{-4L}$.
The expected $\pi$-mass of rows containing no retained $F$ is
at most $2^{-L}+N^{-2L}$. Except with probability
$O(2^{-L})$ the retained $F$ support an $(R/2)$-spread
probability law.
\end{lemma}

\begin{proof}
For $L\ge N$ take $x_0=x_1$ and remove $W$ from the row to
obtain $F$. Otherwise run the proof of
Lemma~\ref{lem:spread-frag} at final density $p$, which is
possible under the hypothesis on $pR$. Keep the original row
$x_0$ attached to every portion of mass, together with a second
tag, initially the same row. If the fragment $D$ is planted
into a new sample and the posterior fragment $D'$ is chosen,
also choose its second tag from the current conditional law
given $D'$. Send the mass to $D\cap D'$ with that new second
tag, keeping the old first tag. Discard as before. The first
tag contains the current fragment, while the second tag lies
inside the union of the samples and the fragment, since
$D'$ lies in the fresh sample union $D\cap D'$. At the end,
take the final second tag as $x_1$ and shrink the fragment to
$x_1\setminus W$. Average these rules over the component
samples given $W$.

Before intersection and discard, the posterior pair consisting
of $D'$ and its second tag, averaged over the planted pair and
the fresh sample, has exactly the old law. This follows by the
posterior identity, normalizing and multiplying back for a
subprobability. Intersection preserves this new tag, and
discarding only decreases its weights. Iteration proves the
averaged domination. The first-tag domination is pointwise
because first tags never change. The loss is at most the
bound from the earlier proof. There are at most $N^{2L}$
possible $F$, so removing the light ones loses at most
$N^{-2L}$ more. First-tag domination gives the bound on
uncovered rows. It also implies that the retained law on $F$
is $R$-spread before normalization. Except with probability
$O(2^{-L})$ at least half the mass remains, by Markov's
inequality.
\end{proof}

\begin{lemma}\label{lem:maskspread}
Let $U$ be a product mask of rate $v$ and suppose
$vR\gg l$. Except with probability $\exp(-\Omega(vR/l))$
the members of the support of $\pi$ contained in $U$
support a probability law of spread at least $c_0 vR/l$,
for an absolute constant $c_0>0$.
\end{lemma}
\begin{proof}
Use $t_0=\lfloor vR/(C l)\rfloor$ independent samples of
rate $C l/R$ with $C$ sufficiently large. Add an independent
product mask so that their union has rate $v$. Each sample
separately contains a member with probability at least $0.95$
by the posterior proof down to size zero, whose sum of
loss bounds is at most $1/31+1/63$. By a binomial tail
estimate the probability that a quarter or more of the
samples fail is $\exp(-\Omega(t_0))$.
Given their enlarged union $U$, each sample individually is a
thinning of $U$ at rate $C l/(vR)$. If its conditional failure
probability is above $1/2$, the conditional expected fraction
of failures is above $1/2$, so the probability of at least a
quarter failures is at least $1/4$. Thus except on the indicated
exceptional event, sample one such thinning given success and
choose any witness. Its probability of containing a given
nonempty $J$ is at most $2(C l/(vR))^{|J|}$.
\end{proof}

\subsection{Revealing only some labels during a partition}
\label{subsec:reveal}

Fix $\omega>0$, take $u$ from Lemma~\ref{lem:weakmatch}, and
take $\delta>0$ small enough for that lemma and $\delta<\omega/4$.
Set $0<\xi<\delta/(4u)$ and $r=m^{-\xi}$.
The next lemma prepares one level of a sequence of masks.
The new mask is used at the later levels, so we need fixed
labels only where this mask is present.

\begin{lemma}\label{lem:adaptivepartition}
Let $\nu$ be a law on words of density at most $2^h$ relative
to a law satisfying the mask condition at rate $r$. Fix a set
$V'$ of cells. Draw a word from $\nu$ and an independent
$m^{-\omega}$-thinning $U$ of $V'$. Except on a set of joint
probability $o(1)$ we can partition the outcomes, for each
$U$, into parts with the following properties.
\begin{enumerate}
\item Each part has an associated set $S$, with
$|S|\le C_u m^{\delta/2}(h+1)$.
The words of that part agree on $U\cap S$.
\item On the complement of $S$ the conditional word law of
the part satisfies \eqref{eq:weakmatching}.
\end{enumerate}
\end{lemma}

\begin{proof}
By \eqref{eq:mask-matching} every matching of $j$ sets of size
at most $u$ has avoidance probability under $\nu$ at most
\begin{equation}\label{eq:starting-m}
                     2^{h+1-m^{-\delta/2} j}
\end{equation}
for large $m$. In particular this holds on the whole ground
set, including cells outside $V'$.

We reveal membership in $U$ only as needed. Initially no cell
is marked. At a node with a current word law, as long as
at least $N^{-4}$ of its mass remains in the node's unprocessed
remainder, test the normalized remainder for a violation of
\eqref{eq:weakmatching} on unmarked cells. If none exists,
keep this entire remainder as a terminal part. Otherwise choose
one violation by a fixed rule, say with $j\ge m^\delta$ sets.
Separate the event of avoiding this matching from the remainder
as a new branch and continue processing the rest of the node.
An unprocessed remainder below $N^{-4}$ is discarded. Every
separated branch thus has relative mass at the node at least
$N^{-4}2^{-m^{-\delta}j}$.

On a separated branch mark all cells of that matching.
Reveal membership in $U$ on these cells. Among them let $s'$
count those in $U$. These membership bits on $V'$ are fresh
independent bits, since neither the previous path nor the
choice of matching used any of them. Except with probability
at most $N^{-4}$,
\[
                     s'\le 4u m^{-\omega}j+8l ,
\]
as follows by bounding $\mathbb E 2^{s'}\le
\exp(u m^{-\omega}j)$ and applying Markov's inequality.
Discard exceptions. Split the branch by the word's values
on these $s'$ cells. Discard values of conditional probability
less than $2^{-s'}N^{-4}$, losing at most $N^{-4}$ total.
Recurse on the retained parts. Every positive step marks
new cells, so the depth is at most $N+1$ and the discarded
joint probability is $o(1)$.

For any fixed full mask $U$, a terminal path with separated
branches of lengths $j_i$ is contained in the avoidance event
for their disjoint union. Write $J=\sum_i j_i$. Its $\nu$-mass
is at least
\[
  2^{-m^{-\delta}J-4u m^{-\omega}J-O(l)(1+J/m^\delta)} .
\]
This follows by multiplying the branch and value bounds and
the last remainder bound. There is no charge for membership
bits of the fixed $U$, since for the decisions made the
unrevealed mask was independent of the word. Compare with
\eqref{eq:starting-m}. If $J>0$ then $J\ge m^\delta$, so the
entire negative exponent in the lower bound is
$o(m^{-\delta/2}J)$ in magnitude. Consequently
$J\le 2m^{\delta/2}(h+1)$. The marked union $S$ has size at
most $uJ$ and has the required fixed labels. The law at a
terminal remainder passes the test on the other cells.
Revealing any remaining membership bits does not change it.
\end{proof}

\subsection{The rectangle and parameters}
\label{subsec:fullframe}

Fix $0<a<1/8$ with $2a<\varepsilon$.
Take an integer $K>8(d+3)/a$ and set
\[
  p=m^{-3a/4},\quad \omega=a/(100K),\quad
  r_0=1,\quad r_i=m^{-3i\omega},\quad
  v_i=m^{-(3i-1)\omega}\qquad (1\le i\le K).
\]
Choose $u,\delta,\xi$ as in Lemma~\ref{lem:adaptivepartition},
and let $r=m^{-\xi}$. Fix $\eta_*$ from Lemma~\ref{lem:maskpost}.
We may decrease it so $0<\eta_*<1/10$.
The constants
\[
 \eta_j=2^{j-K}\eta_* \quad (1\le j\le K),\qquad
 A_j=m^{2a-ja/K}\quad(0\le j\le K)
\]
will be used in consecutive restorations. In particular
$A_K=m^a$ and $A_{j-1}/A_j=m^{a/K}$.

Keep a rectangle of inputs within the current protocol node.
Coordinates designated as fixed have fixed Alice pointers,
and the matching Bob cells have the required answers. Temporary
queries are recorded separately and need not be fixed.
Additional cells of Bob may be fixed. Every free row of Alice
avoids all fixed cells. On the remaining coordinates Alice
has a nonempty uniform set $X$ of rows. On Bob's remaining
cells we keep the support of a law $\mu$, possibly nonuniform.
Write
\[
 d_X=n'\log m-\log |X|,\qquad
 d_Y=M+\log\max_y \mu(y)
\]
for the deficiencies when $n'$ coordinates and $M$ cells,
respectively, remain. These quantities are nonnegative.
All restrictions will preserve the designated fixed answers.

We recall two elementary rules. On Alice's side, in a nonempty
collection of rows, choose a pointer set $P$ maximizing
$A^{|P|}\Pr[P\subseteq x]$. The empty set competes, so the
group containing $P$ has relative mass at least $A^{-|P|}$.
Given this group the remaining pointers are $A$-spread, by
maximality. Extract the group and repeat on the remainder
as needed. If a group has mass at least $2^{-h}A^{-|P|}$
in the original collection, fixing those coordinates changes
$d_X$ by at most $h-|P|\log(m/A)$.

On Bob's side choose a word on cells $T$ maximizing
$2^{(1-\eta)|T|}$ times its current probability. On conditioning
on that word and removing $T$, the remaining law has parameters
$(\eta,0)$ by maximality. When the current distribution is a
restriction of the original law to mass at least $1/2$,
normalized, this operation changes the original $d_Y$ by at
most $1-\eta|T|$. If the original law satisfies
$(\eta',b)$ with $\eta'<\eta$, the maximizing choice obeys
\begin{equation}\label{eq:t-budget}
                       |T|\le(b+1)/(\eta-\eta').
\end{equation}

Our main step begins with $A_{j-1}$-spread Alice rows, for
some $1\le j\le K$, and a Bob law satisfying the mask condition
at rate $r$. Separate parts on Bob's side by the maximizing
rule at $\eta_j$. Repeatedly do this on the unprocessed
remainder as long as it has mass at least $1/2$ in $\mu$.
Each separated part $\beta$ thus has a set $T_\beta$ of fixed
cells and a law $\mu_\beta$ on its other cells satisfying
$(\eta_j,0)$. Its fixed labels are the maximizing word.

If any such $|T_\beta|<m^{a/2}$, choose that part directly.
At least $1-m^{-a/2}$ of the Alice rows avoid all its fixed
cells by spread. Keep those rows. This step makes no queries,
costs $O(m^{-a/2})$ in $d_X$ and at most one in $d_Y$,
and yields $A_j$-spread rows and parameters $(\eta_*,0)$.
Otherwise some bin $t_0\le |T_\beta|<2t_0$ of total probability
$\Omega(1/l)$ exists, by using intervals starting at $m^{a/2}$
and doubling. Normalize the law on that bin for the purpose
of finding compatible parts. We will measure the final cost
relative to the \emph{original} law.

\begin{lemma}\label{lem:full-restore}
In this latter case one can ask at most $O(KL_1)$ queries
and pass to a rectangle consistent with the answers retained
at the end of the step, where
\[
                L_i=\left\lceil
               \max\{m^{a/8}, t_0 m^{-ia/2}\}\right\rceil
                  \qquad (1\le i\le K).
\]
For every answer path the resulting free Alice rows are
$A_j$-spread and their deficiency has increased by at most
$O(L_1 l)$. Bob's resulting law satisfies the mask condition
at rate $r$ and has parameters $(\eta_j,O(L_1 l))$.
Moreover
\[
                       \Delta d_Y\le 1-\eta_j t_0+O(L_1 l).
\]
The number bound counts even queries whose answers will later
be ignored within this step. Only the queries specified at the
end of the step are required to be fixed in the new rectangle.
\end{lemma}

The distinction in the last sentence is useful. A deterministic
decision tree can use some queried values only for choosing a
subrectangle. At a later time it may re-use such values when
they are required, counting the query again in the upper bound.
The simulation need only guarantee every completion of the
currently fixed answers when reaching a leaf.

\subsection{Constructing the masks in the restoration}
\label{subsec:buildmasks}

\begin{proof}[Proof of Lemma~\ref{lem:full-restore}]
Set $L_0=t_0$ and let $k$ be the first $i\ge1$ with
$L_i\le m^{a/3}$. Then $k\le K$ since $t_0\le N$.
In particular
\begin{equation}\label{eq:level-slack}
 L_i l^C=o(L_{i-1}),\qquad
 m^{-5a/8}L_{i-1}+l=O(m^{-a/16} L_i)
      \qquad(1\le i\le k)
\end{equation}
for every fixed $C$. These bounds follow from the ratio
$m^{-a/2}$ before the floor on lengths is reached and from
$L_{i-1}>m^{a/3}$ when the next length is rounded up to
$\lceil m^{a/8}\rceil$.

For each $i$ and product mask $W_i$ of rate $p$, apply
Lemma~\ref{lem:two-tags} to the original uniform law $\pi$
of $X$ and length $L_i$, using $R=A_{j-1}$. Write
$\mathcal F_i(W_i)$ for the retained fragments, including
the empty fragment when retained. We will also use this same
deterministic rule for $W_i$ whose distribution differs from
the product law. Say a row is uncovered at level $i$ if it
contains no member of $\mathcal F_i(W_i)$.

At the first level we also need the following groups. For each
base part $\beta$ and partial row $F$ of size at most $L_1$,
start with
\[
           \{x\in X:F\subseteq x,\ x\cap T_\beta\subseteq F\}.
\]
On this collection group the pointers outside $F$ by the
maximizing rule at $A_j$, as long as the remaining mass measured
in the original $X$ is at least $N^{-100 L_1}$. Write $P$ for
the extra fixed pointers in such a group. Its original mass
is at least $N^{-100 L_1}A_j^{-|P|}$ and at most
$A_{j-1}^{-|P|}$. In particular
\begin{equation}\label{eq:extra-p-size}
               |P|\le100L_1\log N/\log(A_{j-1}/A_j)=O(L_1).
\end{equation}
For each $\beta$, let $\mathcal B_\beta$ be the union of
the uncovered remainders over these choices of $F$. Its
original mass is at most $N^{-98L_1}$. All the free rows
of any retained group avoid $T_\beta$.

\paragraph{States.}
At level zero draw a word $y$ from the normalized bin.
The state consists of the base part $\beta$ containing it,
$U_0$ equal to the full set of currently unfixed cells and
$S_0=T_\beta$. The conditional law of $y$ given this state
has its fixed labels on $S_0$ and is $\mu_\beta$ elsewhere.
A state at level $i$ will contain $W_i,V_i,U_i$, a set $S_i$
and a part of a word partition, where
\[
                 W_i,V_i\subseteq U_{i-1},\qquad
                       U_i\subseteq V_i .
\]
It comes with a conditional law of $y$, constant on $S_i\cap U_i$
in the sense that all words there agree. The earlier states
are not included in this state. For any word in its support
we can take an earlier history realizing that word and the
state. Conditional laws below refer to the particular stage
at which a state was formed. We will keep only events of
probability $1-o(1)$ at each level, normalizing after removal.
At the final level $k$ only $W_k,V_k$ and the word are needed.

Throughout the construction maintain
\begin{equation}\label{eq:base-ind}
    \mathcal L(y,U_i)\ \le\ O(l)\,\mu\times B_{r_i}
\end{equation}
pointwise after marginalizing over other variables, for $i<k$.
The initial bin gives this at $i=0$. We will have
$|S_i|\le L_i$ for $1\le i<k$ and $|S_0|<2 L_0$.

\paragraph{Transition.}
Given the state at $i-1$, draw $V_i,W_i$ as follows, without
using any other information about $y$. In a reference experiment
draw independent product masks $V_i,W_i$ at rates $v_i,p$ on
all currently unfixed cells, and a further independent product
mask so the union has rate $r_{i-1}$. This is possible since
$v_i+p\le r_{i-1}$, including the case $r_0=1$.
Use the reference conditional law given that union $U_{i-1}$.
First sample $V_i$. Then sample $W_i$ given $U_{i-1},V_i$
with the additional condition
\[
                            W_i\cap S_{i-1}=\varnothing.
\]
Given $U_{i-1},V_i$, the reference choices in $W_i$ are
independent. On $V_i$ their rate is $p$. On the rest of the
union the rate is $p(1-v_i)/(r_{i-1}-v_i)$, at most
$2p/r_{i-1}$ for large $m$. The extra condition therefore
changes pointwise probabilities by a factor at most
\[
  2^{C(p/r_{i-1})L_{i-1}}\le 2^{C m^{-5a/8}L_{i-1}}
\]
with an absolute constant $C$. By \eqref{eq:base-ind}, before
or after any discards of probability $o(1)$ at this level,
\begin{equation}\label{eq:stage-density}
 \mathcal L(y,V_i,W_i)\ \le\
  2^{h_i}\,\mu\times B_{v_i}\times B_p,
   \qquad h_i=C'\big(l+m^{-5a/8}L_{i-1}\big)
\end{equation}
for a large enough fixed $C'$. Importantly, the two reference
masks on the right are independent. If we keep only $y,V_i$,
the extra condition costs nothing, because $V_i$ was sampled
first. We have
\begin{equation}\label{eq:level-v}
                \mathcal L(y,V_i)\ \le\ O(l)\,\mu\times B_{v_i}
\end{equation}
even after the small discards. The constants in the $O(l)$
bounds may increase by fixed factors at the at most $K$ levels.

\paragraph{Ensuring compatibility between levels.}
We keep transitions with the following properties.
\begin{enumerate}
\item The original $\pi$-mass of rows uncovered at level $i$
is at most $2^{-L_i/2}$, and the retained fragments support
an $(A_{j-1}/2)$-spread probability distribution.
\item At level one every retained $F_1$ has a second tag
$x_1\notin\mathcal B_\beta$ with $F_1=x_1\setminus W_1$.
At a later level $i$ every retained $F_i$ has a second tag
$x_i$ covered at level $i-1$, with $F_i=x_i\setminus W_i$.
\item At level one the mask $(W_1\cup V_1)\setminus S_0$
has the conclusion of Lemma~\ref{lem:maskpost} for the
conditional law $\mu_\beta$. At a later level $i$ the
mask $(W_i\cup V_i)\setminus S_{i-1}$ is shattered by
the conditional word law of the previous state.
\end{enumerate}

We verify that the total cost is $o(1)$ probability. For
part 1 use Lemma~\ref{lem:two-tags}, Markov's inequality and
\eqref{eq:stage-density}, noting $h_i=o(L_i)$.
For part 2 at level one, condition on the base part. The
density of $W_1$ from product rate $p$ is bounded by
$2^{o(L_1)}$ by the extra-condition bound since $U_0$ is
the whole set. Thus the expected second-tag mass in
$\mathcal B_\beta$ is at most $2^{o(L_1)}N^{-98L_1}$.
With probability $1-o(1)$ it is below $N^{-4L_1}$, so
every retained fragment has an eligible second tag.

At a later level we must account for the fact that $W_i$
is sampled inside a specific $U_{i-1}$. A marginal bound
on $W_i$ alone would not justify conditioning on this set.
Before disclosing $U_{i-1}$, fix $W_{i-1},V_{i-1}$.
The set $\mathcal B$ of rows uncovered at level $i-1$ now
has mass at most $2^{-L_{i-1}/2}$ by part 1 there.
The thinning producing $U_{i-1}$ from $V_{i-1}$ is described
below. In particular it need not give a product sample on
the whole ground set given these two masks. We will verify
the necessary joint estimate explicitly.

Integrate first over the reference transition at level $i$,
paying at most $2^{h_i}$ for the extra condition. Under the
reference transition the law of $W_i$ depends only on
$U_{i-1}$. The pair $W_{i-1},V_{i-1}$ has joint density
at most $2^{h_{i-1}}$ from independent reference products,
and $U_{i-1}$ is drawn as a fresh $m^{-\omega}$-thinning of
$V_{i-1}$ before a discard of probability $o(1)$. Thus
\[
  \mathcal L(W_{i-1},W_i)\le
             2^{h_i+h_{i-1}+1}\, B_p\times B_p.
\]
Indeed in this comparison law $U_{i-1}$ has product density
$r_{i-1}$ independently of $W_{i-1}$ and generates a new
product sample $W_i$ by the union construction.
The law of the pair need not be close to that product in
total variation. Its density bound suffices. Apply the
second-tag estimate to an independent product $W_i$ for
each $W_{i-1}$ passing part 1. The expected second-tag mass
in $\mathcal B$ on these outcomes is at most
\[
                   2^{h_i+h_{i-1}+1-L_{i-1}/2}.
\]
It is below $N^{-4L_i}$ with probability $1-o(1)$ by
\eqref{eq:level-slack} and Markov. This proves part 2.

For part 3, conditional on the previous state,
$(W_i\cup V_i)\setminus S_{i-1}$ is a product mask on
a subset of its free cells, dominated by a product mask of
rate $(p+v_i)/r_{i-1}\le m^{-\omega}$ on all free cells for
large $m$. In fact the conditioning on avoiding $S_{i-1}$
only sets those cells to zero in $W_i$ and leaves the other
reference choices unchanged. Use Lemma~\ref{lem:maskpost}
at level one, and Lemma~\ref{lem:weakmatch} on later levels.
Both desired properties are preserved on passing to subsets.
The hypothesis for later levels is supplied next.

\paragraph{Forming the next state.}
After the tests, discard values of $W_i,V_i$ whose marginal
likelihood ratio relative to $B_p\times B_{v_i}$ is below
$2^{-l}$, losing at most $2^{-l}$ of the mass. Conditional on
each remaining pair of masks, the law of $y$ has density at
most $2^{h_i+l}$ relative to $\mu$ by \eqref{eq:stage-density}.
Here we have marginalized all preceding states. If $i<k$,
apply Lemma~\ref{lem:adaptivepartition} to this law with
$V'=V_i$. Draw $U_i$ as a fresh $m^{-\omega}$-thinning of
$V_i$ and perform its partition, discarding the stated
exceptional set. Together with the masks, the resulting part
defines the new state. The conditional word law agrees on the
part's $S_i\cap U_i$, and outside $S_i$ it satisfies
\eqref{eq:weakmatching}. The size bound on $S_i$ follows from
\[
     C_u m^{\delta/2}(h_i+l+1)\le L_i
\]
by \eqref{eq:level-slack}. Equation \eqref{eq:level-v}
implies \eqref{eq:base-ind} by the fresh thinning and
renormalization. This completes the inductive construction.
Each use of a conditional law in the tests at level $i$
uses the law at the preceding stage, before the current tests.
No assumption of independence after discarding is required.

\paragraph{The shortest list.}
At level $k$ choose $W_k,V_k$ for which the retained
fragments \emph{inside} $V_k$ support a law of spread at least
$c_0 v_k A_{j-1}/(2l)$. Such a choice exists by part 1,
Lemma~\ref{lem:maskspread} and \eqref{eq:stage-density}.
Indeed, for each fixed $W_k$ passing part 1, an independent
$V_k$ fails with probability at most
$\exp(-\Omega(v_k A_{j-1}/l))$, and $h_k=O(m^{a/3})$
while $v_k A_{j-1}\ge m^{a-3K\omega}$.

For any coloring and the conditional law of $y$ given these
masks, use \eqref{eq:mask-shrink} at $q=m^{-a/2}$ with
$h=h_k+l$. The bound is $o(1)$ since $\xi<a/12$.
Hence some such fragment $F_k\subseteq V_k$ is shattered by
this conditional law. For detail, if every fragment missed a
word, apply sign alignment to the family with these words.
A product mask of rate $q/2$ contains some member with
probability at least $0.95$ by posterior sampling, since
$q v_k A_{j-1}/l\gg l$. For every fixed coloring the agreement
coupling at rate $q$ bounds the success probability for the
prescribed words by $o(1)$, a contradiction.

\paragraph{Making the queries.}
Query the output coordinates of $F_k$. Choose a word realizing
the answers and a supporting history. For $i$ decreasing from
$k$ to $2$, we have $F_i\subseteq V_i$ with the required labels.
The second tag in part 2 supplies a retained $F_{i-1}$
such that
\[
                   F_{i-1}\subseteq x_i\subseteq W_i\cup F_i
                                                \subseteq U_{i-1}.
\]
Query the coordinates of $F_{i-1}$, using any answers already
known for repeated coordinates. Its intersection with $S_{i-1}$
is contained in $F_i$ because $W_i$ avoids $S_{i-1}$.
The required labels there already hold on the entire previous
state. On all its other cells the answers can be realized by
part 3. Choose that word of the previous state and a history
supporting it back to this state. The choice may change the
earlier history, and we no longer require any later state.
All retained transition properties needed for the next move
hold because they were imposed before that previous state
was formed.

At level one use the eligible tag $x_1$ in part 2. Because
$F_1=x_1\setminus W_1$ and $W_1$ avoids $T_\beta$, this
row belongs to a retained group for $F_1,\beta$ with extra
pointers $P\subseteq W_1$. Ask the queries for $P$. The
labels on $F_1\cap T_\beta$ are already correct. On
\[
            E=(F_1\setminus T_\beta)\cup P
                          \subseteq (W_1\cup V_1)\setminus S_0
\]
use part 3 and Lemma~\ref{lem:maskpost} for the received
labels. Retain the resulting Bob law with the indicated fixed
positions, and retain the Alice group. These choices fix
precisely the new query coordinates of $F_1\cup P$ required
in the new rectangle. Other queries served to choose the
rectangle. Their values need not hold on the entire rectangle.

Alice's remaining pointers avoid the new fixed Bob cells and
have spread $A_j$. Their deficiency increased by at most
$100L_1\log N$ using the group's lower mass bound. By
\eqref{eq:extra-p-size} the number of queries is $O(KL_1)$.
Bob's cost of choosing the base part is at most
$1-\eta_j|T_\beta|$. The additional tilt costs
$6(|E|+1)\log N=O(L_1 l)$ in both the deficiency and the
projection overhead. On the other cells the mask condition
holds by construction. This proves Lemma~\ref{lem:full-restore}.
\end{proof}

\subsection{The complete simulation}

\begin{proof}[Proof of the lower bound in Theorem~\ref{thm:fullindex}]
At the start of each protocol step Alice is $m^a$-spread
and Bob has parameters $(\eta_*,0)$. The full input sets
with their uniform laws meet these conditions. On receiving a
communication split take a branch of mass at least $1/2$
for the player speaking, with respect to the current law,
and condition on that branch. Alice is now at least
$(m^a/2)$-spread, and Bob has $(\eta_*,1)$.
Only one side changes and its deficiency rises by at most one.

Group Alice's rows at $A_0=m^{2a}$ until at least a fraction
$1/l$ of the post-split Alice mass has been extracted.
Each group with pointer set $I$ has mass at least
$(1-1/l)A_0^{-|I|}$. Sample a row from the extracted union
and use its group's $I$. This law is $(m^a/(2l))$-spread
since $I$ is inside the row. A product mask of rate $r$
contains one of these sets with probability at least $0.95$
by the spread estimate. With probability $1-o(1)$ it has
the property in Lemma~\ref{lem:maskpost} for Bob. Choose such
a mask and an $I$ in it. Ask those $h=|I|$ queries, retain
the group and use the law given by that lemma on the remaining
Bob cells for the answers. In particular this works for the
empty query set. In addition to the cost of the communication
split, the deficiency changes obey
\begin{equation}\label{eq:firstcharge}
 \Delta d_X\le-\log(1-1/l)-(1-2a)h\log m,\qquad
 \Delta d_Y\le6(h+1)\log N.
\end{equation}
The new Alice rows are $A_0$-spread and Bob has the mask
condition at rate $r$.

Now perform the restorations in order $j=1,2,\ldots$.
In the small case of Section~\ref{subsec:fullframe}, stop and
the invariant is recovered. In the other case apply
Lemma~\ref{lem:full-restore} and proceed to the next restoration.
This must stop by $j=K$. Indeed, if the current large bin
starts at $t_0\ge m^{a/2}$, then $L_1\le 2t_0m^{-3a/8}$.
By \eqref{eq:t-budget} applied at $\eta_{j+1}$, every
next part has size $O(L_1 l/(\eta_{j+1}-\eta_j))$,
at most $t_0 m^{-a/4}$ for large $m$. The first size is at
most $N$ and the number $K$ was chosen large enough to reach
the small case.

Charge the total number of queries to
\[
                       \Phi=d_X+m^{-a/8} d_Y .
\]
This is nonnegative and initially zero. Put
$\tau=(1-2a-o(1))\log m$, with the vanishing term chosen
uniformly in the steps. By \eqref{eq:firstcharge}, the
communication split and initial grouping increase $\Phi$ by
at most $1+o(1)-\tau h$. The final small case costs
$O(m^{-a/2})+m^{-a/8}=o(1)$. In each large case,
\[
   \Delta\Phi\le O(L_1 l)+m^{-a/8}(1-\eta_j t_0+O(L_1 l)).
\]
Since $L_1 l=o(m^{-a/8}t_0)$ and the minimum of the fixed
$\eta_j$ is positive, the decrease pays at least
$\tau$ times all queries of this restoration, including the
ones used only for intermediate choices. Summing along a
path of communication cost $C$ bounds its query count by
$(1+o(1))C/\tau$.

At a leaf the current rectangle realizes every completion
of the answers required in the invariant. Indeed the free
rows are $m^a$-spread, and a product mask of rate $r$ both
contains such a row and has the conclusion of
Lemma~\ref{lem:maskpost} for Bob with positive probability.
That row realizes all remaining words against the retained
Bob support. When no free coordinates remain nonemptiness
suffices. The common output of the reached leaf is therefore
correct for the input word of the decision tree.
All choices before a query can be fixed from the finite
query history. Repeated questions need only use their
previous answers. The argument bounds decision tree depth,
without a claim about the time to find the tree.
Minimizing over protocols gives
$D_c\ge (1-2a-o(1))D_q\log m$, as required.
\end{proof}

\section{Lifting to rectangle and triangle DAGs}
\label{sec:indexdag}

Use the relation $\mathcal R$ and index gadget of
Section~\ref{sec:fullindex}. A rectangle DAG has $S$ nodes
in a finite directed acyclic graph. Each node $v$ carries
a rectangle $X_v\times Y_v$ of gadget inputs. The root has
the whole domain, each internal rectangle is covered by the
union of two child rectangles, and a leaf carries an answer
correct throughout its rectangle. Children can extend outside
the parent. We use this model as in \cite{GGKS}.

A triangle DAG allows each node to have as its feasible set
any set of pairs satisfying $f_v(x)\le g_v(y)$ for arbitrary
real functions. The root, cover and leaf requirements apply
to these sets. Strict inequalities are equivalent by ordering
the two lists of values with an appropriate tie rule.
Rectangles are special cases. We use this terminology as in
\cite{GGKS,ColorLift}.

In the query game the player keeps a partial assignment to the
$n$ output coordinates. It starts empty. The player may erase
any of its entries, or ask for a missing bit, receiving either
value from an adversary. A new answer occupies a slot before any subsequent erasure.
An erased bit may have changed value
when next requested. The player wins by giving an answer valid
for \emph{every} completion of the current assignment.
Let $w=w(\mathcal R)$ be the minimum width of a strategy
guaranteeing a win, measured by the maximum number of entries
simultaneously kept. Strategies can use the history. In particular
there is no charge for planning a move.

\begin{theorem}\label{thm:indexdag}
\label{thm:trianglefull}
For every fixed $d\ge1$ and $\varepsilon>0$, all sufficiently
large $m$, and $1\le n\le m^d$, every triangle DAG solving the
index lift of $\mathcal R$ satisfies
\[
                       S\ge m^{(1-\varepsilon)w}.
\]
\end{theorem}

The obstacle to following a single path is that the costs from
Section~\ref{sec:fullindex} can add up along the whole path.
Instead we prepare a collection of rectangles at every node,
exceptional only on a small set of rows and columns. We use
two facts. We can respect the ordering of a triangle when
resampling a row while avoiding previously fixed cells.
Also a conditional law used to plan queries can be replaced
at the end by a larger set of inputs. This second step releases
the previous restrictions while keeping every answer still in
play.

All logarithms without subscripts are to base two. Fix
$0<a<1/8$ with $4a<\varepsilon$. Use the parameters of
Section~\ref{subsec:fullframe} for $d,a$, including
$l=\lceil\log(2N)\rceil$, $N=\lceil m^{d+1}\rceil$,
$A_0=m^{2a}$ and $A_K=m^a$. Identify a row with its set of
$n$ pointers $(i,x_i)$, one in each coordinate $i$.
A partial row has at most one per coordinate.

\subsection{Changing the law in a restoration}

Here is the specific variant of Lemma~\ref{lem:full-restore}
we need. Use a universe $D$ of at most $N$ cells and a subset
$U\subseteq D$. All Alice's currently free rows lie inside $U$
and are $A_0$-spread under their uniform law. We have
a law of $(y,\beta)$ with a finite part index $\beta$ and $y$ a word on $U$ whose marginal
satisfies the mask condition at rate $r$. For each possible
$\beta$ there is a set $T_\beta\subseteq D$ of size at most
$B_0$, a word $b_\beta$ on it, and an available law
$\lambda_\beta$ on $D\setminus T_\beta$ with parameters
$(\eta_1,0)$. We require only
\[
                y|_{U\cap T_\beta}=b_\beta|_{U\cap T_\beta}
                     \quad\text{almost surely}.
\]
An available Bob input corresponding to $\beta$ is obtained by
combining $b_\beta$ and a supported word of $\lambda_\beta$.

\begin{lemma}\label{lem:dag-switch}
There is an adaptive strategy that for every sequence of replies
fixes further Alice pointers by queries and passes to a nonempty
uniform subset of the rows and a law on available Bob inputs
for a single $\beta$, which may depend on the replies. The queried pointers
kept fixed agree with the replies. The remaining rows are
$m^a$-spread and avoid every designated fixed Bob cell. On all
other Bob cells in $D$ the resulting law has parameters
$(\eta_*,0)$. The number of queries, including temporary ones,
is $O_{a,d}(B_0m^{-3a/8})$. The number of cells fixed in $D$
is $O_{a,d}(B_0+1)$.
\end{lemma}

\begin{proof}
If some possible part has $|T_\beta|<m^{a/2}$, select it
directly. Keep the rows avoiding its cells, a fraction at least
$1-m^{-a/2}$, and use $\lambda_\beta$ and the fixed word.
This suffices since $A_0(1-m^{-a/2})\ge m^a$ for
large $m$.

Otherwise take a dyadic bin $t_0\le |T_\beta|<2t_0$ of
probability $\Omega(1/l)$ under the given joint law, as in
Section~\ref{subsec:fullframe}. Use the construction in
Section~\ref{subsec:buildmasks} with $j=1$, the marginal of
$y$ as $\mu$, and this bin. We specify the modifications so as
to justify using a different law for the final answers.

\begin{enumerate}
\item All the masks and intermediate words are on $U$.
Take $U_0=U$ and $S_0=T_\beta\cap U$ in the initial state.
Use the joint law conditioned on the bin. This gives
\eqref{eq:base-ind} since conditioning costs $O(l)$.
The size bound $|S_0|<2t_0$ holds. The groups for $F,\beta$
can use either $S_0$ or $T_\beta$ since every row lies in $U$.

\item In part 3 of the compatibility test at level one,
require the conclusion of Lemma~\ref{lem:maskpost} for
$\lambda_\beta$ on $D\setminus T_\beta$, on the mask
$(W_1\cup V_1)\setminus S_0$. Given the initial state this
mask is dominated by a product mask of rate $m^{-\omega}$
on $D\setminus T_\beta$, by putting zero probability on
the cells outside $U$. The test passes with probability
$1-o(1)$ by the same lemma, since $m^{-\omega}\le r$.
The test uses the available law for the given part and is
independent of which $y$ within the part supplied the history.

\item Equations \eqref{eq:stage-density} and \eqref{eq:level-v}
use at level one only the marginal bound, the size of $S_0$
and sampling conditional on the state. The first two tests
involve the rows and masks and the indicated set $S_0$.
Thus the estimates for them are unchanged. The formation of
all further states, the shortest list and the descent down to
the first list use only the marginal bound, the mask condition,
and properties of the constructed states. In particular the
word in a supporting history at level one still has the
required values on $S_0$.
\end{enumerate}

At the last move the labels on $F_1\cap S_0$ are correct
under $b_\beta$. Use $\lambda_\beta$ in the certified test
for $E=(F_1\setminus S_0)\cup P$. This yields precisely the
needed answers on $F_1\cup P$, the mask condition on
$D\setminus(T_\beta\cup E)$ and parameters
$(\eta_1,O(L_1l))$ there. Thus the enlarged ground set is
restored as well. If the set $E$ is empty use the empty case of
the test. We have $A_1$-spread rows avoiding all fixed cells.
This application drops the claim on the change of Bob's
deficiency in Lemma~\ref{lem:full-restore}. It uses no estimate
on the probability of an available input under the starting
law.

Now run the ordinary restorations for $j=2,\ldots,K$,
stopping at the first small case, as in the complete
simulation. Each subsequent part size is bounded by the
previous large bin's lower endpoint times $m^{-a/4}$, by
\eqref{eq:t-budget}. Thus we stop within $K$ steps. Each
large case starting at $t$ uses $O(Kt m^{-3a/8})$ queries
and fixes $O(t)$ cells, and the final small case uses no
queries. Its size, if preceded by a large case, also satisfies
the size decrease just given. This proves both bounds.
\end{proof}

\subsection{Keeping the order of the rows}

In the following variant of Lemma~\ref{lem:two-tags}, each
row may have common fixed pointers, and $x^*$ denotes its set
of remaining pointers. A score $f(x)$ is any real function of
the row. It will be the row function of the triangle at the
next node.

\begin{lemma}\label{lem:ordered-tags}
Let the free pointers in a law $\pi$ on rows be $R$-spread.
Let $W$ have product law at rate $p'$ with $p'R\gg l$, and
let $L\ge1$ be an integer. There is a subprobability
$\rho_W$ on triples $(x,F,x')$ satisfying
\[
       f(x')\le f(x),\qquad
       F=(x')^*\setminus W\subseteq x^*,\qquad |F|\le L .
\]
The two rows are in the support of $\pi$. The first row's marginal
is dominated by $\pi$ for every $W$ and the second row's, averaged
over $W$, is dominated by $N^{3L}\pi$.
For independent $x\sim\pi$ and $W$, except with probability
at most $(l+1)2^{-L}+N^{-2L}$, some $F\subseteq x^*$ has
\[
          \rho_W\{(z,G,z') : G=F,\ f(z')\le f(x)\}
                                   \ \ge\ N^{-4L}.
\]
\end{lemma}

\begin{proof}
Use the two tags of Lemma~\ref{lem:two-tags}. In each round
order the posterior choices by the score of their second tag.
Given the previous samples, the current weighted law on
fragments with their tags is fixed. Plant a current fragment
$D$ in the fresh product sample of rate $\lambda=2^{24}/R$.
Given the planted union $U$, the posterior law has density
proportional to $\mathbf1_{\{D\subseteq U\}}\lambda^{-|D|}$
relative to the weighted law, retaining its tags.

If the current second tag is $t$, consider the posterior
probability of a new second tag of score at most $f(t)$.
Discard this contribution if that probability is less than
$2^{-L}$. Otherwise sample from the posterior subject to this
score bound. For each fixed $U$ the initial second tag of the
planted contribution itself has the posterior distribution.
In a probability distribution on an ordered set the total mass
of entries with cumulative probability below $b$ is at most
$b$. The expected discard due to the order test is therefore
at most $2^{-L}$ per round.

On the rest, posterior weights increase at most $2^L$ times.
As in Lemma~\ref{lem:two-tags}, intersect the fragments,
keeping the old first tag and new second tag, and discard
intersections larger than half the current size bound $j$.
By the calculation in Lemma~\ref{lem:spread-frag} these
discards have total expectation at most
\[
              2^L\sum_{j>L}(2^{-5j}+2^{-6j})\le2^{-L}.
\]
The needed spread still holds pointwise because a portion of
mass can only shrink its old fragment, or be discarded.
By posterior resampling the expected new second-tag marginal
is at most $2^L$ times the previous one. There are at most
$l$ rounds, giving the factor $2^{lL}\le N^{3L}$. As before
enlarge the union to $W$, finish by shrinking the fragment
to $(x')^*\setminus W$ and average given $W$. Every second
tag has score at most the initial score. If $L\ge N$ the
same rule with no rounds suffices.

For each possible $F$, disregard triples for which the
cumulative mass of second tags of at most their score among
triples with this $F$ is below $N^{-4L}$. This costs at most
$N^{2L}N^{-4L}=N^{-2L}$ mass. Every first tag $x$ still
represented has the property in the lemma, measured in the
original $\rho_W$. Its first marginal is at most $\pi$,
so the expected lost mass bounds the failure probability for
an independent $x$ and $W$.
\end{proof}

\subsection{Rows protected against arbitrary old restrictions}

Set $p'=m^{-a/4}$. Let $B$ be an upper bound on the number of
fixed cells to be avoided, and put
\[
 L=\begin{cases}
 0&B<m^{a/2},\\
 \lceil16p'B\rceil&B\ge m^{a/2}.
 \end{cases}
\]
Take any collection $X$ of full rows with a score $f$. Mass of
a row set will mean its size divided by $m^n$ unless a different
reference is specified.

\begin{lemma}\label{lem:dag-rows}
For any $k>0$, except for rows of mass at most $2^{-k}$ in $X$,
the following holds. For \emph{every} set $T$ of at most $B$
cells, with probability at least $0.9$ over a product mask $W$
of rate $p'$ on its complement, there is a nonempty group
$G'\subseteq X$ satisfying the following conditions for the
given row $x$. This group need not contain $x$.
\begin{enumerate}
\item All $x'\in G'$ have $f(x')\le f(x)$.
\item Some partial row $C\subseteq x\cup W$ is common to $G'$
and
\[
                   |C|\le \frac{k}{(1-3a)\log m}+C_1L
\]
for a constant $C_1$ depending only on $a,d$.
\item After removing $C$, the pointers in $G'$ avoid $T$ and
are $A_0$-spread under the uniform law in $G'$.
\end{enumerate}
\end{lemma}

\begin{proof}
Suppose the exceptional rows have mass at least $2^{-k}$ and
choose a witnessing set $T_x$ for each of them. Use the
maximizing rule of Section~\ref{subsec:fullframe} at $m^{3a}$
on their uniform law. This gives a group $G$ of exceptional
rows with common pointers $I$, of mass at least
$2^{-k}m^{-3a|I|}$ and at most $m^{-|I|}$. Hence
\[
              |I|\le k/((1-3a)\log m).
\]
Write $\pi$ for the uniform law on $G$. Its pointers outside
$I$ are $m^{3a}$-spread.

For $L=0$ take $x$ of maximum score in $G$. At least
$1-Bm^{-3a}$ of the group avoids $T_x$ on the free pointers,
so it retains spread at least $A_0$. With $C=I$ this works
for every $W$, a contradiction.

For $L>0$, fix for the moment $x\in G$. For every
$H\subseteq T_x\cap(x\setminus I)$ of size at most $L$,
take the rows in $G$ with score at most $f(x)$ whose pointers
outside $I$ meet $T_x$ exactly in $H$. Fix $H$ and extract
groups by the maximizing rule at $A_0$ on the remaining
pointers until the remainder has $\pi$-mass below $N^{-22L}$.
Let $D_x$ be the union of remainders for these choices of $H$,
of $\pi$-mass at most $N^{-20L}$. In an extracted group with
additional common pointers $P$, the group's $\pi$-mass lies
between
\[
                    N^{-22L}m^{-2a|P|}\quad\text{and}\quad
                    m^{-3a|P|}.
\]
Thus $|P|\le 22L\log N/(a\log m)$. The group with
$C=I\cup H\cup P$ meets all requirements provided
$C\subseteq x\cup W$.

Fix the extractions for every such $x$ before sampling.
Now draw $x\sim\pi$ and independently a product mask $W$ on
\emph{all} cells. The probability of $W\cap T_x=\varnothing$
and failure for $x,T_x,W$ is at least $0.1(1-p')^B$. On the
other hand apply Lemma~\ref{lem:ordered-tags} with $R=m^{3a}$.
Except with probability $(l+1)2^{-L}+N^{-2L}$ we have
$F\subseteq x\setminus I$ for which at least $N^{-4L}$
mass of triples has this fragment and second-tag score
at most $f(x)$. For each fixed $x$, the expected second-tag
mass in $D_x$ is at most $N^{3L}N^{-20L}$, so the probability
that it reaches $N^{-4L}$ is at most $N^{-13L}$. This uses the
independence of the sampled $x$ and $W$. We do not condition
the second marginal on its first tag.

On the complementary events with $W\cap T_x=\varnothing$,
take a second tag $x'$ outside $D_x$ with this fragment and
score at most $f(x)$. Its free intersection $H$ with $T_x$
is a subset of $F$, because $x'\setminus I\subseteq W\cup F$.
Thus $x'$ is in an extracted group and all its common pointers
lie in $x\cup W$. This proves success. The error bound is
less than $0.1(1-p')^B$ for large $m$ since
$(1-p')^B\ge2^{-3p'B}$, $p'B\ge m^{a/4}$, and $L\ge16p'B$,
giving the contradiction.
\end{proof}

\subsection{The triangle simulation}

\begin{proof}[Proof of Theorem~\ref{thm:indexdag}]
We can assume $S\le m^n$ since $w\le n$. Choose
\[
  \rho=\eta_*/4,\quad k=\left\lceil\log(S/\rho)\right\rceil,\quad
  h=k/\log m,\quad B=\lceil k m^{a/16}\rceil .
\]
In particular $-\log(1-\rho)<\eta_*$. The choice of $B$ makes
the additional row cost $L=O(k m^{-3a/16})=o(h)$ in
Lemma~\ref{lem:dag-rows}, including the case $L=0$. Thus the
row size bound there is at most $3h$.

Prepare each node after preparing all its strict descendants.
On each side remove all lines declared exceptional by any
of those descendants. On the surviving row and column domains
use the same inequality $f_v(x)\le g_v(y)$. The preparations at
this node may use its own exceptional lines. On the row side
declare exceptional precisely the exceptions of
Lemma~\ref{lem:dag-rows} in the surviving domain. Its total
lost mass, measured in the full row domain, is at most $2^{-k}$.

\paragraph{Columns.}
Prepare the columns for every partial row $C$ of size at most
$3h$ and every bit string on it. Put
\[
  k_Y=k+\left\lceil\log
       \sum_{j=0}^{\min(n,\lfloor3h\rfloor)}\binom nj(2m)^j
                     \right\rceil=O_d(k),\qquad B_0=k_Y/\eta_1.
\]
Indeed the sum is one if the upper index is zero, and otherwise
its logarithm is $O(h\log(nm))$.
Consider a surviving column $y$ with the prescribed values
on $C$. Require a group of surviving columns with these values
and scores at least $g_v(y)$, agreeing with $y$ on some set
$T_\beta$ outside $C$ with $|T_\beta|\le B_0$, such that the
group's uniform law off $C\cup T_\beta$ has parameters
$(\eta_1,0)$. We can index these choices by $\beta=y$ for
fixed $C$ and labels.

If the columns lacking such a group have mass at least
$2^{-k_Y}$ under the full-domain uniform law, apply the
maximizing rule of Section~\ref{subsec:fullframe} at $\eta_1$
to these bad columns outside $C$. The resulting group fixes
a word on some $t$ cells and has full-domain mass at least
$2^{-k_Y-(1-\eta_1)t}$ and at most $2^{-t}$, hence $t\le B_0$.
Its remaining projection bound follows by maximality.
The column of minimum score in the group would have the
required witness, a contradiction. Declare the union of
these exceptions across all choices exceptional. The union
costs at most $2^{-k}$ of the full domain. These groups need
not form a partition.

\paragraph{Invariant.}
Keep a nonempty rectangle in the current triangle, on the
domains surviving the removal of its strict descendants'
exceptions. Use a uniform row law and a column law on it.
The game assignment consists exactly of the indices of
a partial row $B_{\rm row}$ common to the rows. The columns
have the given answers on $B_{\rm row}$ and fixed values
throughout a designated set $T\supseteq B_{\rm row}$ of
at most $B$ cells. On its complement the column law has
parameters $(\eta_*,0)$. The free row pointers avoid $T$
and are $m^a$-spread.

At the root use the surviving domains with their uniform
laws and $B_{\rm row}=T=\varnothing$. The total losses
on each side are at most $S2^{-k}\le\rho$. The full-domain
probabilities for nonempty patterns increase by a factor
at most $(1-\rho)^{-1}$, so the requirements hold.
At any leaf we can give its answer since all completions
occur by the same argument as at the end of
Section~\ref{sec:fullindex}.

\paragraph{Choosing a child.}
At an internal node take a median $b$ of the first child's
row scores under the current row law. If columns with
$g_1\ge b$ have mass at least half, take them and the
rows with $f_1\le b$. Otherwise take columns with $g_1<b$
and rows with $f_1\ge b$. In this case every such pair
must be in the second child. Thus a subrectangle keeping at
least half the mass on each side lies in one child. Its
rows and columns avoid this child's own exceptions as well
as all its descendants' exceptions. After conditioning on
the selected sets, the free pointers are at least
$(m^a/2)$-spread and the column law off $T$ has parameters
$(\eta_*,1)$.

\paragraph{Choosing the pointers.}
Draw a product mask $W$ of rate $p'$ outside $T$. Since
every selected row is good for the child, with probability
at least $0.8$ over $W$, at least half these rows admit
witnessing groups in Lemma~\ref{lem:dag-rows} for this $W,T$.
For any such $W$, associate a witness to each qualifying row
$x$. Sampling uniformly among these rows induces an
$(m^a/4)$-spread law on
\[
                J=C\setminus(B_{\rm row}\cup W)
                              \subseteq x\setminus B_{\rm row}.
\]
Moreover $C\cap T\subseteq B_{\rm row}$.

Independently draw a product mask $M$ of rate $r/2$ off $T$.
For each such $W$, it contains a possible $J$ with probability
at least $0.95$ for large $m$ by the spread sampling estimate
of Section~\ref{sec:fullindex}. Unconditionally $W\cup M$
has product law at rate at most $r$ on these cells, so is
good for Lemma~\ref{lem:maskpost} with probability $1-o(1)$.
Fix simultaneous success and a witnessing $x$ and group.
Thus $C\setminus B_{\rm row}\subseteq W\cup M$.
These choices precede any new replies.

\paragraph{Asking and releasing.}
Erase every old entry except the indices of $C\cap B_{\rm row}$
and ask all indices of $C\setminus B_{\rm row}$. An index
with a different pointer is asked afresh. For any replies
apply Lemma~\ref{lem:maskpost}. We get a law supported on
the selected columns realizing the whole word on $C$ and with
the mask condition on
\[
         U=D\setminus T,\qquad D=([n]\times[m])\setminus C .
\]
Use the joint distribution of the word on $U$ and $\beta=y$
for the full column so obtained. The free pointers of the
witnessing row group are in $U$. The column preparation gives
the data for Lemma~\ref{lem:dag-switch}, since every such $y$
avoids the child's exceptions. On $U\cap T_\beta$ the required
agreement holds. Furthermore, writing $f,g$ for the child's
scores, every row $x'$ of the witnessing group and column $y'$
of any of these available groups satisfy
\[
                  f(x')\le f(x)\le g(y)\le g(y').
\]
They can therefore be used in the child regardless of
membership in the parent.

Apply Lemma~\ref{lem:dag-switch}. Keep even temporary replies
during its construction, using them for repeated indices.
Then erase the temporary answers, retaining the answers on $C$
and every additional one designated by that lemma. Its new
row group and column law, with the values on $C$ restored,
satisfy the invariant. Indeed the number of cells fixed is
at most $3h+O_{a,d}(B_0+1)\le B$ for large $m$. The groups
used already exclude all strict descendants' exceptions.

\paragraph{Width.}
After the initial erasures in any move the maximum number of
entries until reaching the child is at most
\[
  \frac{k}{(1-3a)\log m}+O_{a,d}(L+B_0 m^{-3a/8})
             =\left(\frac1{1-3a}+o(1)\right)\frac{k}{\log m}.
\]
All choices can be made from the finite history and DAG
and fixed deterministically. The walk reaches a leaf because
the graph is acyclic. For $w\ge1$ this gives
\[
          \log_m S\ge (1-3a-o(1))w-O_{a,d}(1/\log m)
                              \ge (1-\varepsilon)w .
\]
For $w=0$ the conclusion is immediate.
\end{proof}

\subsection{Polynomially growing alphabets}
\label{subsec:fullalpha}

Use an alphabet $\Sigma$ of $b$ symbols instead of two
for the output word and the entries of the column. A query
asks for one symbol. The definitions of width, depth and the
communication tasks are otherwise unchanged.

For earlier multicolor simulation statements, see Roughgarden
and Weinstein~\cite[Theorem 5.5]{RW} and Song~\cite[Section 4]{Song}.
For Boolean-valued functions Song proves the depth lower bound
with coefficient $1/100$ when $n,b\le m^{1/1000}$. Here $n$ can
be any fixed polynomial in $m$. We choose the alphabet exponent
after fixing this polynomial and the desired loss in both bounds.

\begin{theorem}\label{thm:alphaindex}
For every fixed $d\ge1$ and $\varepsilon>0$ there is a constant
$\tau>0$ such that for all large $m$, all $1\le n\le m^d$ and
$2\le b\le m^\tau$, both
\[
           S\ge m^{(1-\varepsilon)w},\qquad
           D_c\ge (1-\varepsilon)D_q\log m
\]
hold in this alphabet, with $S$ counting triangle DAG nodes.
The deterministic upper bound is
$D_c\le(\lceil\log m\rceil+\lceil\log b\rceil)D_q$.
\end{theorem}

\begin{proof}
The upper bound is direct transmission. We give all parameter
changes for the two lower bounds. Choose $a$ with $5a<\varepsilon$
and $0<a<1/8$, and take $K,p,\omega,r_i,v_i$ as in
Section~\ref{subsec:fullframe}. We keep the same notation $u$
for the maximum size in the matching test. The next steps
specify the order of the small constants. All estimates are
uniform over the stated range of $b$.

\paragraph{The matching lemma.}
At any fixed exponent $\gamma>0$ use the binary proof of
Lemma~\ref{lem:weakmatch} at exponent $\gamma/2$ to choose the
matching size $u$ and then any sufficiently small $\delta>0$.
This gives the lemma for symbol words at mask rate $m^{-\gamma}$
whenever $\tau<\gamma/2$. In detail, for a fixed coloring
take the set of cells where a symbol agrees with that coloring.
Its binary indicators satisfy the full binary matching
test. For each requested one use the corresponding color,
and for each requested zero choose any other symbol.
Avoidance of the binary matching implies avoidance of this
symbol matching. Lemma~\ref{lem:weakmatch} gives shattering
by the binary indicators with probability $1-o(1)$ on a
product mask of rate at most $m^{-\gamma/2}$. In particular
the mask is contained in the agreement set of some supported
word. It cannot then include any set whose chosen missing
word agrees with the coloring. Sign alignment works for
$b$ symbols since the union of the demands at one vertex
still has size at least one whenever nonempty. Aligning missing
words and using independent uniform colors divides the location
rate by $b$ instead of two. Average over uniform colorings using location rate
$bm^{-\gamma}$ before alignment, which is at most
$m^{-\gamma/2}$.
This proves the assertion.

Take $u,\delta$ by this rule for $\gamma=\omega$, with
$\delta<\omega/4$. Choose $0<\xi<\delta/(4u)$.
For the proof of Lemma~\ref{lem:maskpost} take
$\widehat u,\widehat\delta$ by the rule for $\gamma=\xi/2$.
Choose
\[
  0<\nu<\min(a/64,\widehat\delta/4),\qquad
  0<\tau<\min(\xi/4,\nu/(2\widehat u)).
\]
Set $r=m^{-\xi}$, $\eta_*=m^{-\nu}$, and as before
$\eta_j=2^{j-K}\eta_*$. Write $b_0=\log b$.

\paragraph{Projection and masks.}
Use the projection bound $2^{c-(b_0-\eta)|E|}$ for parameters
$(\eta,c)$ and use independent uniform symbols as labels
for the mask condition. The network proof is identical
with the $b^j$ possible words instead of $2^j$. The sum
of deleted mass is still $O(N^{-6})$ since $b\le N$.
After deletion the avoidance probability for the new matching
test of size $\widehat u$ is at most
\[
           4\cdot 2^{\eta_*\widehat u j}
                       (1-b^{-\widehat u})^j .
\]
This follows by counting allowed words. Since
$\tau\widehat u<\nu<\widehat\delta$, the bound is at most
$2^{-m^{-\widehat\delta}j}$ for $j\ge m^{\widehat\delta}$
and large $m$. The rest of Lemma~\ref{lem:maskpost} follows
using the preceding matching lemma.

In \eqref{eq:mask-matching} replace $r/2$ by $r/b$, so that
$(r/b)^u\ge m^{-\delta/2}$. In \eqref{eq:mask-shrink} use
$q\le r/b$ and the factor $bq/r$ by thinning.
For Lemma~\ref{lem:adaptivepartition}, in splitting off $s'$
labels discard values of conditional probability less than
$b^{-s'}N^{-4}$. The final negative exponent for the
path-mass estimate is at most
\[
        m^{-\delta}J+4u b_0m^{-\omega}J+
                            O(l^2)(1+J/m^\delta),
\]
still $o(m^{-\delta/2}J)$ for $J\ge m^\delta$. Thus all size
and probability estimates for this partition persist.

\paragraph{Density restoration.}
Use $d_Y=M b_0+\log\max_y\mu(y)$ and the maximizing rule
with weight $2^{(b_0-\eta)|T|}$. The same
$1-\eta_j|T|$ bound on the change and
\eqref{eq:t-budget} follow by cancellation of $b_0$.
The construction of Lemma~\ref{lem:full-restore} uses original
row sampling independent of the alphabet. Its word tests and
partitions just proved give the same support argument.
At the shortest list with $q=m^{-a/2}$, the entropy bound is
\[
              O(m^{\tau+\xi-a/2}(m^{a/3}+l))=o(1).
\]
Here $q\le r/b$, and in the spread sampling after alignment
we still have $(q/b)v_k A_{j-1}/l\gg l$. The final tilt on
$E$ still costs at most $6(|E|+1)\log N$ in deficiency
and projection slack. The next part size after a large
case starting at $t$ is at most
$O(m^\nu L_1 l)\le t m^{-a/4}$, since
$L_1\le2t m^{-3a/8}$. This proves termination and the same
size and query bounds in Lemma~\ref{lem:dag-switch},
with constants independent of $m,b$. In the deterministic
simulation the potential still pays for every query since
$L_1l=o(m^{-a/8}\eta_j t)$ by the choice of $\nu$.
The half restrictions, first grouping and final leaf argument
are unchanged. This gives the claimed depth bound.

\paragraph{Triangle preparation and costs.}
Keep $\rho=\eta_*/4$, so
$k=\log S+\nu\log m+O(1)$. Use $bm$ in place of $2m$ in
the sum defining $k_Y$, which remains $O_d(k)$.
The upper column mass for $t$ fixed cells becomes $b^{-t}$
and the lower mass becomes $2^{-k_Y-(b_0-\eta_1)t}$.
Thus $B_0=O_{a,d}(m^\nu k)$. In the switch this is small
enough for $3h+O(B_0+1)\le B$ and
$B_0m^{-3a/8}=o(k/\log m)$. The ordered row estimates do
not use $b$. The same strategy gives, for positive width,
\[
            \log_m S\ge (1-3a-o(1))w-\nu-O(1/\log m)
                              \ge (1-\varepsilon)w .
\]
All statements apply also to $b=2$ once $m$ is large.
\end{proof}

\section{Consequences for monotone circuits}
\label{sec:indexapps}

In this section a monotone real circuit permits arbitrary
coordinatewise nondecreasing real functions of at most two
arguments at a gate. The inputs are bits and real constants,
and we require the prescribed Boolean answer (a separating
threshold on the output also suffices). This includes monotone
Boolean circuits with binary AND and OR. We count the operation
gates and use logarithms to base two.

The following elementary direction of the communication
correspondence will suffice \cite{GGKS,ColorLift}.
Suppose every row $x$ of a lifted problem specifies a positive
input $P(x)$ and every column $y$ a negative input $Q(y)$.
For each input position $j$ suppose a single answer is correct
on every pair with $P(x)_j>Q(y)_j$. Then any circuit of size
$s$ separating these inputs gives a triangle DAG with at most
$3s+1$ nodes for the problem. Indeed use at each gate the
triangle where its value on $P(x)$ is strictly larger than its
value on $Q(y)$. The output gives the whole domain. At an
operation at least one child comparison must also be strict in
that direction, by monotonicity. Input comparisons have the
required answers. Empty comparisons can be labeled arbitrarily
if used as leaves. Use one node per gate and one per input wire
ending at a source, allowing an extra node for an output that
is already a source. The directed graph is read from the output
toward its inputs.

\subsection{The leading exponent for clique}

\begin{theorem}\label{thm:cliqueleading}
Fix $0<\delta<1$. Uniformly for integers
$2\le c<k\le N^{1-\delta}$, every monotone real circuit on
graphs with $N$ vertices that accepts graphs containing a
$k$-clique and rejects $c$-colorable graphs has size at least
\[
                        (N/k)^{(1-o(1))(c+1)} .
\]
For $c=k-1$ the minimum size, even if required to decide
$k$-clique on all inputs, is
$\binom Nk^{1+o(1)}$ on the logarithmic scale, that is,
its logarithm divided by $\log\binom Nk$ tends to one. The
same conclusion holds for monotone Boolean circuits.
\end{theorem}

We use the graph pigeonhole reduction of de Rezende and
Vinyals \cite[Lemma 3.1]{ColorLift}. Their theorem gives
$N^{\Omega(k)}$ for $c$ proportional to $k$ up to
$k\le N^{1/2-\delta}$, as does related work by
B{\l}asiok and Meierh\"ofer \cite{BlasMeier} for Boolean monotone clique.
The triangle argument in \cite{ColorLift} also applies to the
real gate model. With $m=\lfloor N/k\rfloor$, alphabet size $b$
and width $w$, their bound has the form
$[m/(A b w\log(mk))]^w$ for an absolute constant $A$.
Using all $c$ colors gives $w=c+1$, since fewer pigeons can
be assigned different colors. This already suffices for the
leading term when $c$ tends to infinity subpolynomially in $N$.
For polynomially growing $c$ the loss from $w$ in the denominator
can change the leading coefficient. We need both a lifting bound
without this loss and a nearly full width for short lists.
For a different regime, the constant partial gadget in
\cite{DepthThree} gives an exponential bound for linear width.
It does not give the growing factor $\log m$ in our exponent.

\begin{lemma}\label{lem:almostallholes}
For every $0<\zeta<1/2$ and $2\le c<k$, one can give each
of $k$ pigeons a list of $b=O_\zeta(\log(2k))$ holes in
$[c]$, allowing repetitions, so that the following relation
has width at least $(1-\zeta)(c+1)$. Each input specifies
one list index per pigeon. An answer must give two different
pigeons choosing the same hole.
\end{lemma}

\begin{proof}
We use the online matching argument of Feldman, Friedman
and Pippenger as presented in \cite[Appendix A]{Online},
with separate bounds on the sizes of sets tested and on the
size of the matching. For $c<16/\zeta$, give each pigeon
the whole list of holes. Until $c$ indices are kept, the
adversary assigns a distinct unoccupied hole at each new
query. A proposed pair containing an unqueried pigeon need
not collide, since every list has at least two distinct
entries. This gives width $c+1$.

For $c\ge16/\zeta$ set
\[
               r=\lfloor\zeta c/8\rfloor,\qquad
               s=\lfloor(1-\zeta/2)c\rfloor .
\]
Use lists with at least two distinct entries so that in the
bipartite graph of allowable pairs, with neighborhood $\Gamma$,
\begin{align}
  |\Gamma(U)|&\ge |U| && (|U|\le r),\label{eq:online1}\\
  |\Gamma(U)|&> s+|U| && (r\le |U|\le2r).\label{eq:online2}
\end{align}
To see existence, take $b'=\lceil C_\zeta\log(2k)\rceil$
independent uniform entries per pigeon, then append holes
1 and 2. For $1\le t\le r$ the failure probability of the
first inequality at size $t$ is at most
$k^{2t}(t/c)^{b't}$. For $r\le t\le2r$ the analogous bound
for the second is
\[
         k^t 2^c(1-\zeta/4)^{b't},
\]
since $s+2r\le(1-\zeta/4)c$. Here $c=O_\zeta(t)$.
Taking $C_\zeta=64/\zeta^2$ and using $c\le 16t/\zeta$
in the second estimate, each bound is at most $4^{-t}$, so
the total failure probability is below one.

The adversary keeps a matching of the queried pigeons, and
requires that for every set $U$ of at most $r$ unqueried
pigeons there are at least $|U|$ free neighbors. This holds
at the start by \eqref{eq:online1}. Forgetting any assignment
preserves it. Indeed a set containing the newly free pigeon
gains its former hole in addition to the previously free
neighbors of the other pigeons.

Suppose fewer than $s$ entries are currently kept and pigeon
$p$ is to be queried. Call a set of at most $r$ unqueried
pigeons tight if it has exactly its cardinality in free
neighbors. Take tight sets excluding $p$. Their union is
tight and has size less than $r$. To verify this, the number
of free neighbors is submodular, by the union and intersection
identities for sets. Two such tight sets have an intersection
with at least its cardinality of free neighbors. Their union
therefore has at most its cardinality of free neighbors.
It cannot have size between $r$ and $2r$ by
\eqref{eq:online2} even after the occupied holes are removed.
Thus it is again tight of size less than $r$. This proves
the assertion by finite induction including the empty set.

Let $U_*$ be this union. The invariant for $U_*\cup\{p\}$
supplies a free neighbor of $p$ outside the free neighborhood
of $U_*$. Assign any index naming it. No tight set among
the other pigeons loses a free neighbor and all other sets
of size at most $r$ had slack at least one. This proves
the invariant. No pair can be certified at width at most $s$.
Finally $s+1>(1-\zeta/2)c\ge(1-\zeta)(c+1)$ since $c\ge16/\zeta$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:cliqueleading}]
Put $m=\lfloor N/k\rfloor$. Use $km$ vertices $(i,a)$
for pigeon $i$ and address $a$, with unused vertices isolated.
A row $x$ gives just the clique on $(i,x_i)$, $1\le i\le k$.
A column $y$ colors $(i,a)$ by the hole at index $y_{i,a}$
in list $i$, and gives the graph of all pairs of distinct
colors among the used vertices. Any edge present in the
first graph and absent in the second gives a pair of different
pigeons colliding on the index output. Edges with no such
pair of inputs can have any label.

Fix an arbitrary small $\zeta>0$. We have $k\le m^d$ for
some fixed $d$ depending only on $\delta$ for large $N$.
The list length is $O_\zeta(\log(2k))$, hence below
$m^\tau$ for the $\tau$ of Theorem~\ref{thm:alphaindex}
with $\varepsilon=\zeta$. By the gate comparison and
Lemma~\ref{lem:almostallholes} a circuit of size $s$ satisfies
\[
                      3s+1\ \ge\ m^{(1-\zeta)^2(c+1)}.
\]
Letting $\zeta$ be arbitrarily small proves the uniform
asymptotic lower bound. For $c=k-1$ enumerate the $k$-sets
and test all their edges, giving size at most $O(k^2\binom Nk)$.
Use $(N/k)^k\le\binom Nk\le(\mathrm e N/k)^k$ and
$\log(N/k)\ge\delta\log N$ to obtain the stated ratio.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:partition}]
Use the partition in the introduction, with part sizes differing by at most one. Its number of parts
$t=\lfloor(k-1)/c\rfloor$ lies between $k/(4c)$ and $k$.
Each part has size at most $4cN/k+1$. There are at most
$(C N/k)^{c+1}$ candidate sets in each part by the binomial
bound. Testing one uses $O((c+1)^2)$ gates, which is absorbed
by increasing the absolute constant $C$. Thus the upper bound
is $k(C N/k)^{c+1}$.

For each fixed $c$, Proposition~\ref{prop:small} loses
$O_c(\log\log N)$ in the logarithm relative to the stated
main terms. For $c$ tending to infinity, Theorem~\ref{thm:cliqueleading}
suffices, since
\[
  \frac{\log k}{(c+1)\log(N/k)}\le \frac{1}{\delta(c+1)}.
\]
This covers the range uniformly. Any sequence on which the relative
error stays away from zero has a subsequence on which $c$ is
constant or tends to infinity. For $c=k-1$ the partition test
is the exact clique test, and the final assertion follows from
Theorem~\ref{thm:cliqueleading}.
\end{proof}

\section{Finding a matching edge outside a vertex cover}
\label{sec:matchingdag}

Take a simple graph with $N$ vertices and an arbitrary edge set
$\mathcal E$. A row $x$ is a matching. A column $y$ assigns
one of $b$ labels to each vertex, with $b\ge2$ fixed. Let
$W(y)$ be the vertices with label one and let $G(y)$ consist
of all edges of $\mathcal E$ meeting $W(y)$. The search task
is to find an edge of $x$ outside $G(y)$. In the main example,
$x$ is a perfect matching of a complete bipartite graph while
$|W(y)|$ is at most a small fixed fraction of $N$.

As in Section~\ref{sec:indexdag}, a triangle DAG starts with
the whole row-column domain. At each node the feasible set is
given by $f(x)\le g(y)$, two children cover it at an internal
node, and a leaf specifies one answer correct on the entire
feasible set. Recall that a law on matchings is $R$-spread if
$\Pr[E\subseteq x]\le R^{-|E|}$ for every set $E$ of edges.

\begin{theorem}\label{thm:matchdag}
Fix $b\ge2$, $c>0$ and $0<\delta<1$. For all sufficiently
large $N$ suppose $N^c\le R\le N^2$. Suppose the row domain
supports an $R$-spread probability law. Allow any column domain
of uniform mass at least $1/2$ in $[b]^N$. Then every triangle
DAG solving this search problem has size at least
\[
                            2^{R^{1-\delta}} .
\]
\end{theorem}

A graph need not be bipartite for this statement. If the task
has no answer on some pair, there is no solving DAG and the
bound is vacuous. The law on rows can be far from uniform.

\begin{corollary}\label{cor:perfectnear}
Fix $0<\gamma<1$. On bipartite graphs with $n$ vertices per
side, any monotone real circuit of fan-in two that accepts all
graphs with perfect matchings and rejects every graph of
matching number below $\gamma n$ has size
\[
                              2^{n^{1-o(1)}}
                    \quad\text{or larger.}
\]
The lower bound holds even if the required negative answers
are restricted to graphs consisting of all edges incident to a
vertex set of size below $\gamma n$.
\end{corollary}
\begin{proof}
For uniform perfect matchings of the complete bipartite graph
the probability of containing a specified $j$-edge matching is
$1/(n(n-1)\cdots(n-j+1))\le(e/n)^j$. The geometric mean of
the first $j$ factors is at least that of all $n$, and
$n!\ge(n/e)^n$. Choose $b>2/\gamma$. With probability tending
to one a uniform labeling has $|W(y)|<\gamma n$, and then
the matching number of $G(y)$ is bounded by $|W(y)|$.
Comparing gate values on $x$ and $G(y)$ as in
Section~\ref{sec:indexapps} gives a triangle DAG with at most
$3s+1$ nodes from a circuit of $s$ operation gates. At an
input comparison the required edge is precisely that input.
Use Theorem~\ref{thm:matchdag} with $R=n/e$, $N=2n$, $c=1/2$
and $0<\delta<\min(\eta,1)$. For all sufficiently large $n$,
$(n/e)^{1-\delta}-\log 4\ge n^{1-\eta}$, so the factor from
the translation to gates is absorbed. Conversely, by K\H{o}nig's
theorem every bipartite graph of matching number below $\gamma n$
is contained in one of the stated negative graphs. Thus for monotone
circuits the restricted negative tests suffice for the full promise.
\end{proof}

For context, Cavalar, G\"o\"os, Riazanov, Sofronova and
Sokolov \cite{CGRSS} proved an exponential lower bound for
monotone Boolean matching circuits. Rao \cite{RaoMatch}
gave a spread matching lemma and obtained $\exp(\Omega(q/\sqrt{k}))$
for Boolean circuits separating matching size at least $k$ from
size below $q$. This gives $\exp(\Omega_\gamma(\sqrt n))$ for
each fixed gap here. The exact Boolean lower bound of
\cite{Claude} has a linear exponent, but its cut negatives can
have matching number $n-1$.
Rao's examples show a difficulty in simply asking for stronger
error bounds. A uniform edge of a complete $s$-by-$s$ subgraph
is $s^2$-spread. A random constant-density vertex set can miss
the entire subgraph with probability $\exp(-O(s))$. To use
a hitting estimate with failure probability $\exp(-\Omega(n))$
when $s\asymp\sqrt n$ would be impossible.

Our proof needs only a constant success probability in the
hitting step. The small error probabilities required for
a union over nodes come from a different preparation of the
two sides. At a node it suffices to obtain some distribution
on each side and preserve three properties. A small common
matching is hit by the vertices of label one. The remaining
edges are spread, and none lies wholly in the vertices fixed
to labels other than one. The unfixed vertices allow a sparse
random sample to be assigned label one. We use a coupling that
places a random graph outside a forbidden set while controlling
its conditional probabilities. This allows passage to a new
small set of fixed vertices at every move.

\subsection{Hitting a matching with some endpoints prescribed}
\label{subsec:mixedhit}

We give the sampling proof since the two types of requirements
have different spread parameters. A family member consists of
pairwise disjoint sets of size one or two on the vertices.
Call these sets its parts. A vertex sample hits the member
if it meets every part. The following argument adapts the
encoding in \cite[Section 2]{RaoMatch}.

\begin{lemma}\label{lem:mixedhit}
Let a law on family members of at most $K\ge1$ parts have the
following bound. The probability of containing any specified
$a$ pairs and $d$ singletons as parts is at most $r^{-a}s^{-d}$.
If $0<p<1$ and
\[
           \frac{p^2r}{K\log^2(2K)}\longrightarrow\infty,
       \qquad
           \frac{ps}{\log(2K)}\longrightarrow\infty,
\]
a product vertex sample of rate $p$ hits some member of the
support with probability $1-o(1)$.
\end{lemma}

\begin{proof}
Use independent product samples of rate
$\beta=p/\lceil\log_2(2K)\rceil$ and enlarge their union
to a product sample of rate $p$. Keep a subprobability
on residual members. Each residual, together with the
vertices sampled so far, suffices to hit an original member,
in the sense that any further set hitting the residual
completes such a hit. Begin with the given law and size bound
$j=K$, taken integral.

At one round let $Z$ be the fresh sample. Given a current
member $x$, choose a member $z$ of the current support for
which the parts missed by $Z$ form a subfamily $D\subseteq x$
of minimum size. This is feasible by $x$ itself. Fix ties.
Move the mass of $x$ to $D$, discarding it if $|D|>j/2$.
The new size bound is $\lfloor j/2\rfloor$. Do not renormalize
the subprobability after a discard. The sampling
invariant follows by using $z$. The spread bounds persist
since $D\subseteq x$.

Condition on all previous samples. For $a+d>j/2$ consider
discarded $D$ with $a$ pairs and $d$ singletons. Give each
vertex an independent uniform color from three colors
$\mathrm{A},\mathrm{B},\mathrm{C}$ and independently a
uniform number from $[\max(1,a)]$. Require the pair vertices
of $D$ to be colored $\mathrm{A}$, the singleton vertices
of $D$ to be colored $\mathrm{B}$, and the other vertices of
$z$ to be colored $\mathrm{C}$. On each pair of $D$ the
numbers must agree, using different numbers for different
pairs. This has probability at least
$3^{-2j}(ea)^{-a}$, with the last factor one at $a=0$,
since the number condition has probability $a!/a^{2a}$ for
$a>0$.

For fixed colors and numbers, use as encoding
$U=Z\cup V(D)$, where $V(D)$ is the union of the parts of $D$.
From $U$ choose the first current member in a fixed order
that is hit by $U$ subject to
the following restrictions. A singleton must be colored
$\mathrm{C}$ or be a vertex of color $\mathrm{B}$ in $U$.
A pair must either have color $\mathrm{C}$ at both ends or
have both ends in $U$ of color $\mathrm{A}$ with equal numbers.
The original $z$ satisfies these restrictions. Every part of
the chosen member missed by $Z$ belongs to $D$. Indeed it
meets $U\setminus Z=V(D)$, which rules out color $\mathrm{C}$.
For a pair, both vertices must then be in $U\setminus Z$
and their numbers recover that pair. Its missed parts are thus a subfamily of $D\subseteq x$,
making this member eligible in the minimization for that $x$.
By minimality the missed parts are exactly $D$. Thus the chosen member contains
$D$, giving at most $2^j$ possibilities for it. Each determines
$Z=U\setminus V(D)$.

The product probability of this $Z$ divided by that of $U$
is at most $\beta^{-2a-d}$. The current mass of members $x$
containing $D$ is at most $r^{-a}s^{-d}$. Sum over $U$, then
average over the colors and numbers. The expected discarded
mass for these $a,d$ is at most
\[
       3^{2j}(ea)^a 2^j(\beta^2r)^{-a}(\beta s)^{-d}
       \le \left(\frac{C K}{\beta^2r}\right)^a
            \left(\frac{C}{\beta s}\right)^d
\]
with $C=1000$, since $18^j\le324^{a+d}$ for $j<2(a+d)$.
Let $u=C K/(\beta^2r)$ and $v=C/(\beta s)$. For every
$l=a+d\ge1$ at most one round has $j/2<l\le j$. Thus when
$u,v<1$ the probability of losing all mass, and hence the
failure probability, is bounded by the expected total loss
\[
  \sum_{\substack{a,d\ge0\\a+d>0}} u^a v^d
                      =\frac{1}{(1-u)(1-v)}-1 .
\]
This is at most $255/16129$ once both bases are at most $1/128$.
They tend to zero under the hypotheses, proving the claim.
The bound is uniform over all laws satisfying the displayed
spread conditions at the given parameters.
\end{proof}

\subsection{Choosing a random graph outside a forbidden set}
\label{subsec:avoid-mask}

The next lemma strengthens a comparison of the type used for
cliques in \cite[Section 4]{RaoMatch}. The bound after
conditioning on the forbidden edges is needed so the process
can continue at the next node.

\begin{lemma}\label{lem:edge-couple}
Assign every edge to one of its endpoints in a designated
set of active vertices, assuming each edge has such an
endpoint. Let $W$ be a product sample of rate $0<p\le1/2$
on the active vertices. Along with $W$ draw any further
finite random data $D$, possibly determined by $W$.
They specify a forbidden set $F$ of edges such that
\begin{enumerate}
\item the assigned endpoint of every forbidden edge lies
outside $W$,
\item at most $t$ forbidden edges are assigned to each vertex.
\end{enumerate}
If $0<q<1$ and $qt\le p$, there is a joint law with a product
sample $U$ of edges of rate $q$, avoiding $F$, and satisfying
for every edge set $A$
\[
                 \Pr[A\subseteq U\mid W,D]\le (q/p)^{|A|}.
\]
\end{lemma}

\begin{proof}
Order the active vertices. At vertex $v$ draw the part $U_v$
on edges assigned to it. Maintain that the earlier $U$ parts
and the indicators of $W$ from $v$ onward have their mutually
independent product laws. Condition for a moment on the earlier
parts and on the indicators \emph{after} $v$. Let $B$ be the
event that some forbidden edge is assigned to $v$.
Its conditional probability $\lambda$ is at most $1-p$.

On $B$, given the actual data, draw the product law of rate
$q$ on this part conditioned to omit its specified forbidden
edges. Its density relative to the product law is at most
$(1-q)^{-t}\le1/(1-p)$ by Bernoulli's inequality.
Denote by $f$ the density averaged on $B$ under the momentary
conditioning. On the complement of $B$ use the density
\[
                            \frac{1-\lambda f}{1-\lambda},
\]
using just the product law if $\lambda=0$.
This is nonnegative, integrates to one and is at most $1/p$.
The mixture is exactly the product law given the earlier parts
and later indicators, proving the invariant.

This describes an actual sequential sampling after all
$W,D$ are drawn, since the averaging uses only their conditional
law at the current stage. Even given all $W,D$ and the earlier
parts, each possible sampling rule at $v$ has density at most
$1/p$. Thus the chance of containing $l\ge1$ prescribed edges
in this part is at most $q^l/p\le(q/p)^l$. Multiplying these
bounds by successive conditioning gives the result.
\end{proof}

\subsection{Preparing the rows and columns}
\label{subsec:matchprepare}

For the proof of Theorem~\ref{thm:matchdag}, fix
\[
 \begin{gathered}
     a=\delta/20,\qquad k=\lceil 2R^{1-\delta}\rceil,\qquad
     R_1=R^{1-a},\quad R_2=R^{1-2a},\quad R_3=R^{1-4a},\\
                 p=R^{-a},\qquad q=R^{-1+3a}.
 \end{gathered}
\]
The parameter $t$ below will satisfy $2k\le t=O_{b,c,\delta}
(k\log N)$, with its precise value chosen in the column
preparation. Row mass is measured under the original $R$-spread
law, column mass under the uniform law on all $[b]^N$.
We need the following version of the row preparation in
Section~\ref{sec:indexdag}. Here a large number of forbidden
edges can arise even when few vertices have been fixed.

\begin{lemma}\label{lem:match-rows}
For any row set $X$ and score $f$, every $x\in X$ outside
an exceptional set has the following property. The exceptional
set has mass at most $2^{-k}$ under the original row law,
before conditioning on $X$. For every set $D$ of at most $t$ vertices write
$B_D$ for the edges inside $D$. With probability at least
$0.9$ over a product sample $U$ of rate $q$ on
$\mathcal E\setminus B_D$ there is a group of rows in $X$
with scores at most $f(x)$, sharing a matching $C\subseteq x\cup U$
of size at most $k$. Their remaining edges avoid $B_D$ and
support an $R_2$-spread law.
\end{lemma}
\begin{proof}
Suppose the failures have mass at least $2^{-k}$.
For each failure choose a witnessing $D_x$. Among the failures,
maximize $R_1^{|I|}$ times the mass of rows containing $I$
over edge sets $I$. This gives a group of mass between
$2^{-k}R_1^{-|I|}$ and $R^{-|I|}$ with common matching $I$.
Its normalized law $\pi$ on rows has $R_1$-spread remaining
edges by maximality and $|I|\le k/(a\log R)$.

Put $M=N^2$ and $L=\lceil 20(qt^2+\log M)\rceil=o(k)$.
For fixed $x$ in this group and each $H\subseteq
(x\setminus I)\cap B_{D_x}$ of size at most $L$, take
the rows of score at most $f(x)$ in the group whose edges
outside $I$ meet $B_{D_x}$ exactly in $H$. From these extract
groups by the same maximizing rule at $R_2$ on the edges
outside $I\cup H$. Continue until the remainder has
$\pi$-mass below $M^{-22L}$. If the additional common edges
are $P$, the extracted mass lies between
$M^{-22L}R_2^{-|P|}$ and $R_1^{-|P|}$ by spread. Hence
$|P|\le22 L\log M/(a\log R)=O_{a,c}(L)$, and
$C=I\cup H\cup P$ has size at most $k$ for large $N$.
The union $D_x^*$ of the remainders for this $x$ has
$\pi$-mass at most $M^{-20L}$.

Draw $x\sim\pi$ and a product edge sample $U$ on \emph{all}
edges at rate $q$, independently. The probability of avoidance
of $B_{D_x}$ and failure of the required conclusion is at least
$0.1(1-q)^{t^2}$. Apply Lemma~\ref{lem:ordered-tags} on
the edge universe with upper bound $M$, common set $I$,
spread $R_1$ and sampling rate $q$. That lemma uses only
sets of size at most $M$, containment, a score, and the
spread bound. Its proof applies verbatim to matchings of
varying sizes, and $qR_1=R^{2a}\gg\log M$. Except with probability at most
$(\lceil\log_2(2M)\rceil+1)2^{-L}+M^{-2L}$, some
$F\subseteq x\setminus I$ of size at most $L$ has at least
$M^{-4L}$ mass of second tags $x'$ of score at most $f(x)$
with $(x'\setminus I)\setminus U=F$ in that lemma's
subprobability. For each fixed $x$ the expected second-tag
mass in $D_x^*$ is at most $M^{3L}M^{-20L}$, so it reaches
$M^{-4L}$ with probability at most $M^{-13L}$.

The combined error is less than $0.1(1-q)^{t^2}$ by the
choice of $L$, since $(1-q)^{t^2}\ge 2^{-3qt^2}$.
On avoidance, a tag outside the remainder has
$H=(x'\setminus I)\cap B_{D_x}\subseteq F$.
Its extracted group has all the required properties since
$C\subseteq x'\subseteq x\cup U$. This is a contradiction.
\end{proof}

\paragraph{Columns.}
Choose a constant $z>1/b$ sufficiently close to $1/b$ so that
the finite-alphabet result following Theorem~\ref{thm:couple}
provides the following guarantee. On any set of at most $N$
vertices suppose a law gives every specified pattern of $l$
labels probability at most $z^l$. Then one can couple a product
sample of rate $2p$ on these vertices inside the vertices
labeled one, except with probability $o(1)$. Indeed
$2p\le N^{-ca/2}$ eventually. Append independent uniform labels
to reach $N$ vertices, use the result at that latter rate
with $w>2/(ca)$, and thin.

For a column set $Y$ with score $g$, prepare each matching
$C$ of size at most $k$ and every possible labeling of its
vertices. There are at most
\[
                        M_0=(k+1)(N^2b^2)^k
\]
choices in total. For that choice require of each $y\in Y$
with the specified labels a group in $Y$ of scores at least
$g(y)$, agreeing with $y$ on a set $T$ of at most $t$ fixed
vertices including those of $C$, and satisfying the pattern
probability bound at $z$ on the complement under the uniform
law in the group. Set
\[
          t=2k+\left\lceil
               \frac{k+\log M_0}{\log(bz)}\right\rceil .
\]
This has the required order. The mass of failures over all
choices is at most $2^{-k}$. Indeed if for one choice the bad
columns have mass at least $2^{-k}/M_0$, fix a further pattern
on $l$ vertices outside $C$ maximizing the remaining mass
times $z^{-l}$. That mass is at least $2^{-k}z^l/M_0$ and at
most $b^{-l}$. Thus $l\le t-2k$, while maximality gives the
pattern bound elsewhere. A minimum-score column of the group
meets the requirement, a contradiction.

\subsection{The triangle argument}
\label{subsec:matchproof}

\begin{proof}[Proof of Theorem~\ref{thm:matchdag}]
Suppose the DAG has fewer than $2^{R^{1-\delta}}$ nodes.
At each node prepare its two domains using the corresponding
scores, excluding first all rows and columns declared exceptional
by strict descendants. Declare the failures of the preparations
exceptional at that node. Each group in the preparation may
contain exceptions of the node itself. Each side loses at most
$2^{-k}$ mass per node, hence $o(1)$ in total.

Keep a rectangle inside the current triangle, excluding the
exceptions of its strict descendants. Use a probability law
on each side and a common matching $I$ in the rows, with
$|I|\le k$. A set $T$ of at most $t$ vertices has fixed
labels in the columns. Every edge of $I$ has an endpoint
among the fixed ones, meaning vertices of label one in $T$.
Write $D$ for the remaining vertices of $T$, whose fixed
labels are different from one. The rows outside $I$ have
$R_3$-spread edges, with no edge inside $D$. The column law
has the pattern bound at $z$ off $T$.

At the root start with the row and column laws restricted to
the surviving sets, $I=T=\varnothing$. The row law is at
least $(R/2)$-spread after normalization. For this first step
only, replace the column pattern bound by the fact that its
domain has full mass at least $1/2-o(1)$ with the uniform
law there.

A leaf is impossible. A fixed edge in all rows must lie in
$I$ by spread, and every such edge is in every column graph.
At an internal node the median argument of
Section~\ref{sec:indexdag} gives a subrectangle in one child
keeping at least half the probability on each side. Its rows
and columns meet that child's preparation requirements.
In particular its rows have $(R_3/2)$-spread edges off $I$
under conditioning.

\paragraph{Meeting the new common matching.}
Use the child row preparation with this $D$. Sample a selected
row $x$ and independently take $U$ on edges outside $B_D$ as
in Lemma~\ref{lem:match-rows}. Conditional on success, choose
one witnessing group with common matching $C\subseteq x\cup U$.
The law of $C\setminus I$ is $r$-spread for $r=R_3/8$.
Indeed the probability before conditioning that any prescribed
$l$ edges outside $I$ belong to $x\cup U$ is at most
$(2/R_3+q)^l$ by summing over assignments to the two sources.
Conditioning costs at most $1/0.9$, and $qR_3\le1$.

Omit edges already hit by fixed ones. On all remaining edges
of $C\setminus I$ remove endpoints in $D$. No empty part
results, because neither source contributes an edge entirely
in $D$ off $I$. This gives a family of disjoint pairs and
singletons on the active vertices outside $T$. The joint
spread bound of Lemma~\ref{lem:mixedhit} holds with $r$ and
$s=r/t$, since each singleton has at most $t$ possible partners.
Here $K=k$ and
\[
              \frac{p^2r}{k\log^2(2k)}
                   =\Omega\left(\frac{R^{14a}}{\log^2 N}\right),
       \qquad
              \frac{pr}{t\log(2k)}
                   =\Omega\left(\frac{R^{15a}}{\log^2 N}\right).
\]
Both diverge for any fixed $c,\delta>0$ in the stated range.
The law of parts has been constructed before either of the
following vertex samples is drawn. Thus a product vertex
sample $W_1$ of rate $p$ on the active
vertices suffices with probability $1-o(1)$ to hit all the
parts for some witnessing group.

Let $W_2$ be another independent such sample. Their union has
rate at most $2p$. With probability at least $1/5$ for large
$N$ there exists a selected column $y$ in the child subrectangle
with $W_1\cup W_2\subseteq W(y)$. Indeed before the median
selection the column law admits a coupling as in the column
preparation, and at least half that law is selected. At the
root instead use a completely uniform labeling, which supports
the coupling directly as $2p<1/b$, and selection retains full
mass at least $1/4-o(1)$.

Fix $W_1$ for which a witnessing row group exists and the
conditional probability of column success over $W_2$ is at
least $1/10$. Indeed the first samples having no row witness
cost $o(1)$, leaving at least $1/5-o(1)$ joint probability.
Fix one such group, its selected row $x$ and its matching $C$
before drawing a fresh $W_2$. Every successful
$y$ now hits all edges of $C$, including those in $I$ and
those hit by fixed ones.

\paragraph{Avoiding the newly fixed vertices.}
For each successful $W_2$ select such a column $y$. Use its
column group at the child for $C$ and the labeling by $y$
on the vertices of $C$. Denote the fixed set by $T'$ and
the vertices of this set not labeled one by $D'$. The whole
group hits $C$ on fixed ones. Also $D'$ is disjoint from
$W_2$. For any row $x'$ of the chosen row group and column
$y'$ of this column group, the child's scores satisfy
\[
                    f(x')\le f(x)\le g(y)\le g(y').
\]
They already avoid all strict descendants' exceptions.
The remaining issue is that an edge of $x'\setminus C$
could be internal to $D'$.

Enlarge $W_2$ by including each old fixed one independently
with probability $p$. This gives a product sample on all
vertices outside $D$. This enlargement stays disjoint from
$D'$ because the new fixed labels agree with $y$ and $y$
still has every old fixed one. No condition on $W_2$ is
imposed in forming this sample. On failure of column selection
we simply use no forbidden edges.

In the edge universe excluding $B_D$ assign each edge to one
of its endpoints outside $D$. Forbid edges in this universe
internal to $D'$ on column success. Each vertex has at most
$t$ assigned forbidden edges and the assigned vertices avoid
the enlarged sample. Apply Lemma~\ref{lem:edge-couple} with
that sample and $q'=C_0\log(2N^2)/R_2$ for a sufficiently
large absolute $C_0$. We have $q't/p=O(R^{-17a}\log^2 N)=o(1)$.
This gives a product sample $U'$ of edges of rate $q'$.

The $R_2$-spread residual law of the chosen row group is
supported on this edge universe. With probability at least
$0.95$ the sample $U'$ contains all edges outside $C$ of
some row of the group, by the posterior sampling bound in
the proof of Theorem~\ref{thm:shatterpower}. Indeed the
expected loss there is at most $1/31+1/63<0.05$. Hence this
happens together with column success with probability at
least $0.05$. Fix successful data, including the enlarged
sample and the choice of column group, for which the conditional
probability of row success is at least $0.04$. Draw $U'$
conditionally on these data and row success, selecting one
contained residual matching and its row. By
Lemma~\ref{lem:edge-couple} the probability its residual
contains any prescribed $l\ge1$ edges is at most
\[
                        25(q'/p)^l\le R_3^{-l}
\]
since $25q'R_3/p=O(R^{-a}\log N)=o(1)$.
The new residuals avoid every edge inside $D'$
since those inside $D$ were already excluded and all others
were forbidden. We have restored all requirements with common
matching $C$ and the new column law. Each step goes to a child
of the current node. Finiteness and acyclicity contradict the
impossibility of a leaf.
\end{proof}

\paragraph{Why the two selections are in this order.}
In Lemma~\ref{lem:edge-couple} the product law of $U$ holds
before conditioning on success of the column choice. It can
fail afterward. For example take five vertices in a cycle,
assign each edge to its preceding vertex and use $p=q=1/2$.
Forbid each edge whose assigned vertex is outside $W$.
When edges are identified with their assigned vertices,
$U\subseteq W$ and equality of the marginal probabilities
forces $U=W$ almost surely. The probability of containing
at least one of the five single-edge matchings is $31/32$.
Given that $W$ misses the first three vertices it falls to
$3/4$. The proof above first obtains joint success by a union
bound and uses conditional spread only after fixing the data.

\section{Scope and verification}
The circuit bounds concern deterministic monotone computation
with binary gates. The lifting results require polynomial
relations between the number of tables and their width.
For growing alphabets the permitted exponent depends on the
chosen loss in the lower bound. The results leave the
complexity of unrestricted circuits open.

\paragraph{What Lean checks.}
The \href{https://github.com/bugduino/astra-papers/tree/main/papers/020-monotone-circuits/lean}{Lean 4 project and proof guide}
give proofs of every theorem, Proposition~\ref{prop:small} and
Corollary~\ref{cor:perfectnear}. In particular the clique
statement concerns the minimum over circuits on simple graphs.
The error bound holds simultaneously for the allowed $k,c$
once $N$ is large enough. For matching the proof covers all
graphs in the promise, as well as the restricted tests by
permutations and vertex covers. The formal proofs construct
the sampling laws and derive both lifting bounds.

\paragraph{How the proofs differ.}
Lean sometimes proves the same conclusion by a different route.
For Lemma~\ref{lem:full-restore} it groups parts by exact size,
uses the same first length $L_1$ and obtains the same orders
of cost with different later lengths and entropy levels.
For Lemma~\ref{lem:dag-switch} the separate calculation of the
sharper query cost uses a stronger initial projection bound
on a grid and returns a spread law supported on the available
rows. The uniform subset assertion in that lemma remains a
written argument. The lifting theorems use a separately proved
switch with a weaker cost estimate that suffices for their
conclusions. The proof guide identifies these differences by
statement. The accompanying programs check small examples.

This preprint has not been peer reviewed. William Bergamo set
the research direction, designed and refined the prompts,
redirected the investigations and requested independent
challenges and improvements. OpenAI Astra produced the
mathematical arguments, most of the text and the code under
his direction.

\end{document}